\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{etoolbox}
\usepackage{mathtools,amssymb}

\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{linkblue}{RGB}{25,55,110}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.7\linespacing\@plus.5\linespacing}{.5\linespacing}%
  {\normalfont\Large\bfseries\centering\let\@secnumfont\bfseries}}

\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{-.5em}%
  {\normalfont\normalsize\bfseries\let\@secnumfont\bfseries}}

\patchcmd{\abstract}{\Small}{\normalsize}{}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\patchcmd{\@setabstracta}{\skip@20\p@}{\skip@44\p@}{}{}

\apptocmd{\ps@firstpage}{\advance\footskip by 14.3pt}{}{}
\renewcommand{\@setauthors}{%
  \par\vspace{\dimexpr\baselineskip+5.14pt\relax}\noindent\makebox[\linewidth][c]{\normalfont\normalsize\authors}\par}

\patchcmd{\maketitle}{\@nx\MakeUppercase{\the\toks@}}{\the\toks@}{}{}
\patchcmd{\@evenhead}{\scriptsize}{\normalsize}{}{}
\patchcmd{\@oddhead}{\scriptsize}{\normalsize}{}{}
\makeatother
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
            urlcolor=linkblue,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={\detokenize{Quadrilateral-Complete Ramsey Numbers r(C_4,K_t) }\unichar{8805}\detokenize{ t^{5/3 - o(1)}}},
  pdfauthor={Dhruv Mubayi and Jacques Verstraete},
  pdfsubject={A lower bound for the Ramsey number of a quadrilateral versus a clique},
  pdfkeywords={Ramsey numbers, quadrilateral-free graphs, independence number, finite geometry}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathcal L}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}

\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip27.36\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@2\p@}{}{}
\renewcommand{\@settitle}{%
  \begin{center}
    \normalfont\huge\unboldmath
    \@title\par
  \end{center}}
\makeatother
\title[$r(C_4,K_t) \geq t^{5/3-o(1)}$]{Quadrilateral-Complete Ramsey Numbers\\[19.6pt]
  $r(C_4,K_t) \geq t^{5/3 - o(1)}$}
\author[Dhruv Mubayi, Jacques Verstra\"{e}te]{%
  {\large Dhruv Mubayi$^1$}\hspace{3em}%
  {\large Jacques Verstra\"{e}te$^2$}}
\thanks{$^1$ Department of Mathematics, Statistics and Computer Science,
  University of Illinois, Chicago, IL 60607.\newline\hspace*{\parindent}\hphantom{$^1$ }%
  Email: \href{mailto:mubayi@uic.edu}{\nolinkurl{mubayi@uic.edu}}.
  Research partially supported by NSF Awards DMS-2552740 and DMS-2153576.}
\thanks{\vspace{2pt}$^2$ Department of Mathematics, University of California,
  San Diego, CA 92093-0112 USA.\newline\hspace*{\parindent}\hphantom{$^2$ }%
  Email: \href{mailto:jverstraete@ucsd.edu}{\nolinkurl{jverstraete@ucsd.edu}}.
  Research supported by NSF-BSF award DMS-2347832.}

\begin{document}

\begin{abstract}
For every sufficiently large integer $n$, we construct a graph on $n$ vertices
with no quadrilateral and with independence number at most $n^{3/5+o(1)}$.
It follows that the Ramsey number of a quadrilateral versus a clique of order
$t$ is at least $t^{5/3-o(1)}$.
This is the first polynomial improvement of lower bounds for Ramsey numbers of bipartite graphs versus $K_t$ supplied by random graphs.
\end{abstract}
\maketitle
\enlargethispage{\baselineskip}

\begingroup
\setlength{\parskip}{6pt}
\section{Introduction}

The
{\em cycle-complete Ramsey number} $r(C_k,K_t)$ for a cycle $C_k$ of length $k$ and a
complete graph $K_t$ on $t$ vertices is the least integer $n$ such that
every graph on $n$ vertices contains a cycle of length $k$ or an
independent set of size $t$. For fixed $k\ge3$ and $t\to\infty$, these quantities have been studied
extensively. For upper bounds see, for instance,
\cite{AKS,CaroLi,EFRS,LZ,Su} and for lower bounds see
\cite{BK,CJMPS,CMMV,Kim,MV,Sp}. For odd cycles, the upper bound
$r(C_{2k+1},K_t)=O_k\bigl(t^{1+1/k}/(\log t)^{1/k}\bigr)$
from~\cite{AKS,LZ,Su} and the recent breakthrough of Ma, Mubayi and
Yang~\cite{MMY} together show that for every fixed $k\ge1$,
\[
                  r(C_{2k+1},K_t)=t^{1+1/k-o(1)}
                  \qquad\text{as }t\to\infty.
\]

The situation for even cycles appears far more challenging.
For quadrilaterals, Spencer~\cite{Sp} proved that
$r(C_4,K_t)=\Omega\bigl((t/\log t)^{3/2}\bigr)$.
The best general lower bound comes from the random $C_{2k}$-free
process. Bohman and Keevash~\cite[Theorem~1.3]{BK} proved that for
every fixed $k\ge2$,
\[
          r(C_{2k},K_t)=\Omega_k\!\left(\frac{t^{1+1/(2k-2)}}{\log t}\right).
\]
For some small values of $k$, one can also use finite geometry.
The authors~\cite{MV} introduced a method of sampling vertices at
random from polarity graphs. For $C_4$ this method gives the same bound
as the random process, and for $C_6$ it improves the bound by a factor
of $\sqrt{\log t}$. Applying it to projective planes and generalized
quadrangles, respectively, the authors showed that
\[
        r(C_4,K_t)=\Omega\!\left(\frac{t^{3/2}}{\log t}\right)
        \qquad\text{and}\qquad
        r(C_6,K_t)=\Omega\!\left(\frac{t^{5/4}}{\sqrt{\log t}}\right).
\]
Using the same sampling argument and an improved count of independent
sets in polarity graphs, Quintero~\cite[Theorem~2]{Qu} recently showed that
\[
        r(C_4,K_t)=\Omega\!\left(\frac{t^{3/2}}{\sqrt{\log t}}\right)
        \qquad\text{and}\qquad
        r(C_6,K_t)=\Omega\!\left(\frac{t^{5/4}}{(\log t)^{1/4}}\right).
\]

In this paper, we give the first polynomial improvement on lower bounds
for even-cycle complete Ramsey numbers, by proving the following theorem:

\begin{theorem}\label{main}
For every $\varepsilon>0$ and all sufficiently large integers $t$,
\[
                      r(C_4,K_t)\ge t^{5/3-\varepsilon}.
\]
\end{theorem}

Szemer\'edi (see Erd\H{o}s, Faudree, Rousseau and Schelp~\cite{EFRS})
proved that
\[
              r(C_4,K_t)=O\!\left(\frac{t^2}{(\log t)^2}\right).
\]
Erd\H{o}s conjectured that the exponent in the upper bound is strictly less than two.

\begin{conjecture}[Erd\H{o}s {\cite[p.~84]{Er88}}]
There exist a real number $\varepsilon>0$ and a positive integer
$t_0$ such that for every integer $t\ge t_0$,
\[
                         r(C_4,K_t)<t^{2-\varepsilon}.
\]
\end{conjecture}

For every fixed $k\ge2$, the random $C_{2k}$-free process supplies
the lower bound $r(C_{2k},K_t)=\Omega_k(t^{1+1/(2k-2)}/\log t)$,
and the upper bound due to Caro, Li, Rousseau and
Zhang~\cite{CaroLi} is
\[
          r(C_{2k},K_t)=O_k\!\left(\left(\frac{t}{\log t}\right)^{1+1/(k-1)}\right).
\]
It seems plausible that neither of these bounds represents the order of magnitude of cycle-complete Ramsey numbers for even cycles, so we make the following conjecture:

\begin{conjecture}\label{conj:even-cycles}
For every integer $k\ge2$ there exists a real number $\theta_k$ with
\[
              1+\frac{1}{2k-2}<\theta_k<1+\frac{1}{k-1}
\]
such that
\[
              r(C_{2k},K_t)=t^{\theta_k+o(1)}
              \qquad\text{as }t\to\infty.
\]
\end{conjecture}

\endgroup
\raggedbottom

\medskip
\subsection*{Organization} In Section~\ref{build} we describe the construction of our graph. The vertex set is partitioned into cells, each of which is further partitioned into fibers. We specify the edges within fibers, between fibers of the same cell and between different cells. In Section~\ref{parameters} we choose the parameters of the construction and describe the random choices of the edges. In Section~\ref{prelim} we collect some preliminary results, including a lemma which allows us to remove quadrilaterals by deleting edges while increasing the independence number by at most a polylogarithmic factor. In Section~\ref{sec:internal} we bound the independence number of the graph of allowed edges between fibers of the same cell. In Section~\ref{sec:cellcycles} we remove quadrilaterals within cells, and in Section~\ref{cycles} we remove quadrilaterals containing edges between different cells. The cells are indexed by the points of an affine plane, and the lines used in the construction are of three types. In Section~\ref{sec:typeI} we study the distribution of edges between fibers in cells on a line of type I, and in Section~\ref{dense} we do the same for lines of types II and III. In Section~\ref{global} we combine these estimates to bound the independence number of the whole graph. Finally, in Section~11 we prove Theorem~\ref{main} by using the graph obtained from the first application of the construction as the graph within each fiber in a second application.

\medskip
{\bf Graph Theoretic Notation.} All graphs are finite and simple.
A graph is \emph{quadrilateral-free} if it contains no copy of $C_4$.
For a graph $G$, let $V(G)$ and $E(G)$
denote its vertex and edge sets. We write $xy$ for the pair $\{x,y\}$.
When an edge is oriented, $xy$ denotes the edge directed from $x$ to $y$.
Let $A=A_G$ be the adjacency matrix of $G$, with $A_{xy}=1$
if $xy\in E(G)$ and $A_{xy}=0$ otherwise. The neighborhood of $x\in V(G)$ is
$N(x)=\{y\in V(G):xy\in E(G)\}$. The degree of $x$ is $|N(x)|$
and the maximum degree of $G$ is $\Delta(G)=\max_{x\in V(G)}|N(x)|$.

\medskip
For $W\subseteq V(G)$, the induced subgraph $G[W]$ has vertex set
$W$ and edge set $\{xy\in E(G):x,y\in W\}$.
Write $e_G(W)=|E(G[W])|$. The set $W$ is independent if $e_G(W)=0$.
The independence number $\alpha(G)$ is the maximum size of an independent
set. The chromatic number of $G$ is the least number of independent
sets into which $V(G)$ can be partitioned.

\medskip
A subgraph of $G$ is spanning if its vertex set is $V(G)$.
For a set $Z$ of edges, $G-Z$ has vertex set $V(G)$ and edge set
$E(G)\setminus Z$. The union $G\cup H$ of two graphs has vertex set
$V(G)\cup V(H)$ and edge set $E(G)\cup E(H)$.
A biclique is a complete bipartite subgraph and need not be induced.
A biclique partition of $G$ is a family of bicliques whose edge sets
partition $E(G)$.

\medskip
{\bf Probabilistic Notation.} We write $\Prob(A)$ for the probability
of an event $A$ and $\E(X)$ for the expectation of a random variable $X$.
For a real random variable $X$ with finite second moment, its variance
is $\operatorname{Var}(X)=\E\big((X-\E(X))^2\big)$.
The indicator $\ind_A$ of a statement $A$ is $1$ if $A$ is true and $0$
otherwise. In particular, $\E(\ind_A)=\Prob(A)$ for every event $A$.
If an event $A$ depends on a parameter $m$, we say that $A$ holds
\emph{with high probability} if $\Prob(A)\to1$ as $m\to\infty$.

\begingroup
\setlength{\parskip}{6pt}
\section{Construction}\label{build}

For a positive integer $x$ write $[x]=\{j\in\mathbb Z:1\le j\le x\}$. Let $Q$ and $r$
be arbitrary prime powers, and let $\F_Q$ and $\F_r$ be the fields
of orders $Q$ and $r$. Fix a quadrilateral-free graph $J$ on $[r]$.

The vertex set of $G$ is
\[
                     V(G)=\F_Q^2\times\F_r^2\times[r].
\]
For $C\in\F_Q^2$ the vertices with first coordinate $C$ form
\emph{cell $C$}. For $P\in\F_r^2$ the vertices $(C,P,j)$ with
$j\in[r]$ form the \emph{fiber at $P$} in this cell.
Write $P_x$ for the second coordinate of a vertex $x$.

\heading{Edges within a fiber}
In each fiber join $(C,P,j)$ to $(C,P,k)$ if and only if $jk\in E(J)$.

\heading{Edges between fibers in one cell}
For $s,b\in\F_r$ the line $y=sx+b$ has slope $s$. A vertical line
has slope $\infty$. Choose a set $\mathcal S\subseteq\F_r$ of at
least two slopes for use in every cell.

To each vertex $x$ assign a line $\ell_x$ in $\F_r^2$ of slope in
$\mathcal S$ which misses $P_x$. Use distinct lines in each fiber.
For vertices $x,y$ in different fibers of one cell, allow the edge
$xy$ if and only if
\[
        P_x\in\ell_y,\qquad P_y\in\ell_x,\qquad
        \text{the line $P_xP_y$ has slope in $\mathcal S$}.
\]
In each cell add any set of allowed edges that creates no quadrilateral.
Call the edges within cells \emph{internal edges}.

\heading{Edges between cells}
Choose ordered pairs $C\to C'$ of distinct cells, called \emph{arcs},
taking at most one orientation of each pair. The \emph{direction}
of an arc is the one-dimensional subspace of $\F_Q^2$ spanned by
$C'-C$. Let $D$ be a positive integer. Give each cell $C$ a binary
word $b(C)=(b_1(C),\ldots,b_D(C))\in\{0,1\}^D$.

Let $\F_{r^2}$ be the field of order $r^2$. In each direction
give every vertex a label in $[D]$ and two coordinates in $\F_{r^2}$.
For each arc $C\to C'$ choose a set $B\subseteq\F_{r^2}^2$.
For vertices $x$ in $C$ and $y$ in $C'$ write $(a,V)$ and $(u,W)$
for their coordinates in the direction of the arc. Allow $xy$ if
and only if in this direction $x$ and $y$ have the same label
$e$, and
\begin{equation}\label{outer}
             b_e(C)\ne b_e(C'),\qquad (a,u)\in B,\qquad V+W=au.
\end{equation}
From the allowed edges between cells choose any set whose addition
to the internal edges creates no quadrilateral. Call the chosen edges
\emph{outer edges}. Let $E(G)$ consist of the internal and outer edges.
\par
\endgroup

\par\addvspace{1.4\baselineskip}
\begin{minipage}{\linewidth}
\centering
\definecolor{fiberink}{HTML}{223A5A}
\definecolor{between}{HTML}{006B64}
\definecolor{across}{HTML}{AF4217}
\definecolor{plane}{HTML}{D8E6F2}
\resizebox{.722\linewidth}{!}{%
\begin{tikzpicture}[x={(1pt,0pt)},y={(.36pt,.68pt)},z={(0pt,1pt)},
    font=\small,line cap=round,line join=round,
    fiber/.style={draw=fiberink,fill=white,line width=1.25pt},
    bridge/.style={draw=between,line width=1.8pt},
    outer/.style={draw=across,line width=1.8pt},
    dot/.style={circle,inner sep=0pt,minimum size=5.5pt,fill=fiberink}]
  \foreach \back/\front/\level in {19/-86/0,86/-19/113}{
    \draw[draw=fiberink!54,line width=.55pt,fill=plane!95!fiberink]
      (0,\front,\level)--(282,\front,\level)
      --(282,\front,{\level-4})--(0,\front,{\level-4})--cycle;
    \draw[draw=fiberink!54,line width=.55pt,fill=plane!80!fiberink]
      (282,\front,\level)--(282,\back,\level)
      --(282,\back,{\level-4})--(282,\front,{\level-4})--cycle;
    \draw[draw=fiberink!60,line width=.65pt,fill=plane!38]
      (0,\front,\level)--(282,\front,\level)
      --(282,\back,\level)--(0,\back,\level)--cycle;
  }
  \foreach \layer/\side/\level in {top/1/113,bot/-1/0}{
    \foreach \j/\cx in {1/47,2/141,3/235}{
      \foreach \n in {0,...,4}{
        \coordinate (\layer-\j-\n) at
         ({\cx+31*sin(72*\n)},{\side*31*(1-cos(72*\n))},\level);
      }
      \draw[fiber] (\layer-\j-0)--(\layer-\j-1)--(\layer-\j-2)
         --(\layer-\j-3)--(\layer-\j-4)--cycle;
    }
  }
  \draw[bridge] (top-1-1)--(top-2-0);
  \draw[bridge] (top-2-1)--(top-3-4);
  \draw[bridge] (bot-1-1)--(bot-2-4);
  \draw[bridge] (bot-2-1)--(bot-3-4);
  \foreach \j in {1,2,3} \draw[outer] (top-\j-0)--(bot-\j-0);
  \foreach \layer in {top,bot}
    \foreach \j in {1,2,3}
      \foreach \n in {0,...,4}
        \node[dot] at (\layer-\j-\n) {};
  \node[xshift=-7pt,yshift=7pt] at (top-1-1) {$x$};
  \node[xshift=-10pt,yshift=-4pt] at (top-1-0) {$v$};
  \node[xshift=10pt,yshift=-4pt] at (top-2-0) {$y$};
  \node[xshift=10pt,yshift=4pt] at (bot-2-0) {$z$};
  \node at (47,72,113) {Fiber at $P_x$};
  \node at (141,72,113) {Fiber at $P_y$};
  \node at (141,-72,0) {Fiber at $P_z$};
  \node[font=\small\bfseries] at (16,0,81) {Cell $C$};
  \node[font=\small\bfseries] at (16,0,28) {Cell $C'$};
  \draw[dashed,fiberink!85,-{Stealth[length=4pt]}] (16,0,70)--(16,0,40);
  \node[across,right=3pt] at (141,0,56) {$V+W=au$};
  \node[across,left=3pt] at (141,0,56) {label $e$};
\end{tikzpicture}}
\par\vspace{.95\baselineskip}
\begin{minipage}{.975\linewidth}\small
\centering
\refstepcounter{figure}\textsc{Figure \thefigure.} Fibers, cells and incidences.
\end{minipage}
\end{minipage}
\par\addvspace{2.45\baselineskip}

\setlength{\parskip}{6pt}
\section{Choice of the parameters}\label{parameters}

We begin with the following choice of the graph inside a fiber.

\begin{lemma}\label{initial}
For all sufficiently large $n$ there is a quadrilateral-free graph $J_n$
on $n$ vertices with $\alpha(J_n)\le n^{2/3+o(1)}$.
\end{lemma}

\begin{proof}
Take $t=\lceil n^{2/3}(\log n)^2\rceil$. Spencer's bound in the
introduction gives $r(C_4,K_t)>n$ for all sufficiently large $n$,
so we may take $J_n$ with $\alpha(J_n)<t$.
\end{proof}

We first take $J=J_r$ in the construction of Section~\ref{build}.
By varying $r$ and taking induced subgraphs, we obtain, for each
sufficiently large $n$, a quadrilateral-free graph $J'_n$ on $n$
vertices with $\alpha(J'_n)\le n^{0.615}$. In the final construction
we take $J=J'_r$. Thus each fiber of size $r$ in the new graph
induces a copy of the $r$-vertex graph obtained in the first step.

\heading{Field orders}
Fix a rational number $0<\eta<10^{-8}$ and let $B_\eta$ be its
denominator in lowest terms. For a positive integer $m$ put
\begin{equation}\label{orders}
 r=5^{4B_\eta m},\qquad Q=r/5,\qquad N=Q^2r^3=r^5/25 .
\end{equation}
Write $R=\F_r$ and $K=\F_{r^2}$, regarding $R$ as a subfield of $K$.
For a field $E$ write $E^\times=E\setminus\{0\}$. Fix a quadrilateral-free
graph $J$ on $[r]$.

Call $\F_Q^2$ the \emph{grid}.
For $C\in\F_Q^2$ and $P\in R^2$ denote cell $C$ and its fiber at
$P$ by
\[
 U_C=\{C\}\times R^2\times[r],\qquad
 \mathcal V_{C,P}=\{C\}\times\{P\}\times[r].
\]
For $z\in R$ the \emph{row} $(C,z)$ is the union of the fibers
$\mathcal V_{C,(z,B_0)}$ over $B_0\in R$.

All estimates involving $r$ are for fixed $\eta$ as $m\to\infty$.

\heading{Directions and arcs}
Put
\[
 d_0=\lceil(\log r)^3\rceil,\qquad d=3d_0,\qquad
 k=\lceil\exp((\log N)^{3/4})\rceil .
\]
A \emph{grid line} is a coset of a one-dimensional subspace of
$\F_Q^2$.
An additive character of a finite field is a homomorphism from
its additive group to the group of complex numbers of modulus one.

\begin{lemma}\label{lem:arcs}
There are $d$ distinct directions, indexed by $[d]$, and a family
of arcs in these directions, each with a color in $[k]$,
with the following properties.
\begin{enumerate}
\item At most one of $(C,C')$ and $(C',C)$ is an arc. Translating
an arc gives an arc of the same color.
\item Every closed walk of three or four arcs, allowing each arc
to be traversed in either sense, uses at most two directions.
\item On each line of a chosen direction and for each $j\in[k]$, let
$H$ be the graph on its $Q$ cells whose edges are the arcs of color
$j$, disregarding orientation. Then $\alpha(H)=r^{o(1)}$.
Let $A=A_H$ and identify the line with $\F_Q$ by an affine parametrization.
There are complex coefficients $a_\chi$,
indexed by the additive characters $\chi$ of $\F_Q$, such that
\[
                 A_{CC'}=\sum_\chi a_\chi\chi(C-C'),
                 \qquad \sum_\chi |a_\chi|=r^{o(1)}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\F_5$ denote the field of order five. Put $a=\log_5 Q$ and
choose $\gamma\in\F_Q$ of degree $a$ over $\F_5$. Represent each
element of $\F_Q$ by a polynomial of degree
less than $a$ in $\gamma$. Let
\[
        b_1=\lceil a^{4/5}\rceil,\quad p_1=\lfloor a/b_1\rfloor,
        \quad L_1=\lceil\log_2 d\rceil .
\]
Since $L_1=O(\log a)$, we have $L_1<p_1$ for large $r$.
For $i\in[d]$ choose distinct binary vectors
$(\epsilon_{i,0},\ldots,\epsilon_{i,L_1-1})$ and take the
directions of slopes
\[
                       t_i=\sum_{j=0}^{L_1-1}\epsilon_{i,j}\gamma^{b_1j}.
\]
For any nonzero polynomial $u$ of degree less than $a$, group its
coefficients into consecutive blocks of length $b_1$, padding the
last with zeros. Thus $u=\sum_{j\ge0}u_j\gamma^{b_1j}$, with each
$u_j$ zero or of degree less than $b_1$. Call $h(u)=\max\{j:u_j\ne0\}$
the height of $u$, and let its leading vector $v(u)\in\F_5^{b_1}$
be the coefficient vector of $u_{h(u)}$.
Let $U$ consist of the nonzero polynomials of degree less than
$b_1(p_1-L_1)$. For $u\in U$ we have $h(u)<p_1-L_1$.
The products $t_i u$ have degree less than $a$, so in taking these
products no reduction modulo the minimal polynomial of $\gamma$ occurs.

For each set $\{v,-v\}$ of nonzero vectors in $\F_5^{b_1}$,
choose a pair in $[d]\times[k]$ and designate one
of the two vectors. For each $u\in U$ with $v(u)$ designated,
let $(i,j)$ be the pair assigned to $\{v(u),-v(u)\}$. For every $C\in\F_Q^2$
take the arc $C\to C+(u,t_i u)$ with color $j$. Since exactly one of $u$
and $-u$ has designated leading vector, this proves property 1.
Two arcs in different
directions have leading vectors distinct even up to sign.

\medskip
\textbf{Closed walks.}
Consider a closed walk of length three or four. For each arc let
$(u,t_i u)$ be its displacement in the direction of traversal,
so both coordinates change sign if the arc is traversed backwards.
Summing over the walk gives $\sum u=0$ and $\sum t_i u=0$.
If exactly three directions occur, let $i$ be the repeated
direction or any direction for a walk of length three. The other two
directions $j,k'$ occur once. Denote the first coordinates of
their displacements by $u'$ and $u''$, respectively.
Subtracting $t_i$ times the first equation from the second gives
\[
                  (t_j-t_i)u'=-(t_{k'}-t_i)u''.
\]
The highest nonzero coefficient of each slope difference is $\pm1$
at a power of $\gamma^{b_1}$. Thus the leading vectors of $u'$ and
$u''$ agree up to sign, a contradiction.

Suppose all four directions are distinct. At least three displacements
attain the largest value $H$ of $h(u)$, since one or two leading
vectors cannot sum to zero. Partition the four slopes by their
highest binary coordinate at which they differ. If both classes
contain a displacement of height $H$, subtract a slope of one
class times the first equation from the second. In the highest
possible block of coefficients only the height-$H$ displacements
in the other class contribute, with the same leading sign.
There must be at least three of them. Interchanging the classes
gives a contradiction.

Consequently one class consists of three displacements of height
$H$, and the other consists of one of smaller height. Partition the
three slopes at their highest differing coordinate, into a pair and
a singleton. Subtract a slope of the pair times the first equation
from the second. Among the three products only that of the singleton
attains the largest height. The product of the fourth displacement
can cancel its leading vector only if the two leading vectors agree
up to sign. This is impossible and proves property 2.

\medskip
\textbf{Independence on a line.}
Let $M_1=5^{b_1}$, $A_1=dk$ and $l=\lceil 10 A_1\log M_1\rceil$.
Choose the pairs in $[d]\times[k]$ independently and uniformly.
Every set of at least $10l^3$ vectors in $\F_5^{b_1}$ contains $l$
vectors whose unordered pair differences are distinct up to sign.
Indeed, after $j$ choices, exclude the chosen vectors, all translates
of chosen vectors by differences of two chosen vectors, and all
midpoints of two chosen vectors. At most $j+j^3+j^2$ vectors are
excluded. For any $l$ vectors with this property, the pairs assigned to
their differences are independent. The probability
that some such choice misses some pair in $[d]\times[k]$ is at most
\[
              A_1 M_1^l\exp\left(-\binom l2/A_1\right)=o(1).
\]
Fix an assignment for which no such choice exists.

Fix a direction $i$ and a color $j$.
Identify the cells on a line of slope $t_i$ by their first
coordinates. Take an independent set in the graph of arcs of
color $j$ on this line. There are at most
$5^{(L_1+1)b_1}$ choices of the coefficients of degree at least
$b_1(p_1-L_1)$. Having fixed these, consider the remaining
blocks of $b_1$ coefficients in decreasing order. For each fixed
choice of higher blocks, fewer than $10l^3$ values of the next block
can occur. Otherwise two have a difference assigned the pair
$(i,j)$ and the corresponding cells are adjacent.
Thus the independence number is at most
\[
             5^{(L_1+1)b_1}(10l^3)^{p_1}=r^{o(1)},
\]
since $L_1 b_1=o(a)$ and $\log l=O(a^{3/4})=o(b_1)$.

\medskip
\textbf{Characters.}
Fixing $h(u)$ and $v(u)$ fixes all coefficients from block $h(u)$
upwards, leaving every lower coefficient arbitrary. Thus the allowed
differences form a disjoint union of at most $p_1 5^{b_1}=r^{o(1)}$
additive cosets. For an additive subgroup $U_0$ of $\F_Q$ let
$U_0^\perp$ consist of the characters trivial on $U_0$.
For $z,w\in\F_Q$ we have
\[
   \ind_{\{w\in z+U_0\}}
       =\frac{1}{|U_0^\perp|}\sum_{\chi\in U_0^\perp}\chi(w-z).
\]
Indeed, if $w-z\in U_0$ then every summand is one. Otherwise choose
an $\F_5$-linear map $g:\F_Q\to\F_5$ vanishing on $U_0$ with
$g(w-z)=1$, by extending a basis of $U_0$ first by $w-z$ and
then to a basis of $\F_Q$. Multiplication by the character
$x\mapsto\exp(2\pi\mathrm i g(x)/5)$ permutes $U_0^\perp$ and
multiplies the sum by $\exp(2\pi\mathrm i/5)$, so the sum is zero.
Taking $w=C-C'$ and summing over the cosets gives the expansion
of $A_{CC'}$. For each coset the absolute values of the coefficients
sum to one. The triangle inequality now gives
$\sum_\chi |a_\chi|\le p_1 5^{b_1}=r^{o(1)}$, proving property~3.
\end{proof}

Choose such a family of arcs. An outer edge inherits the
orientation and color of its arc. Divide the $d$ directions into three
sets of size $d_0$, called types I, II and III. We consider only
grid lines in these $d$ directions.

Types II and III use the same edge rule, with one parameter
taking different values.

\heading{Words and labels}
Put $D=\lceil1000\log(2Q)\rceil$. Choose the words $b(C)$ of length
$D$ so that any two differ in at least $D/4$ positions. In each
direction give each vertex a uniform random label in $[D]$,
independently over all vertices and directions.

\heading{Slopes}
The slope of a nonzero vector in $R^2$ is the slope of the line
it spans. In each cell we assign disjoint sets of slopes to the
$d$ directions. A slope assigned to a direction is called
\emph{permitted} in that direction at that cell. We leave the
slopes in $\mathcal S$ unassigned.

Fix any set $\LL\subset R$ of size $r^\eta$ and put $p=1/(100d_0)$.
For the directions $i$ of type I choose disjoint sets
$\mathcal R_i\subset R$ with union of size at most $r/20$.
We require the following property. Put
$I_i(s)=\ind_{\{s\in\mathcal R_i\}}$ and $Z_i(s)=I_i(s)-p$ for $s\in R$.
For distinct $x,x'\in R^\times$ and any $y,y'\in R$,
\begin{equation}\label{bias}
 \left|\frac1{|\LL|}\sum_{l\in\LL} Z_i(y+lx) Z_i(y'+lx')\right|
                   \le r^{-\eta/3}.
\end{equation}
Assign the slopes in $\mathcal R_i$ to direction $i$ in every cell.

Now choose $\mathcal S$ to be any set of $\lceil r/10\rceil$ elements
of $R$ outside these sets. Put
\[
       \mathcal R=\mathcal S\cup\{\infty\}\cup
                      \bigcup_{i\text{ of type I}}\mathcal R_i .
\]
We call the slopes in $\mathcal R$ \emph{reserved}. Thus
$|\mathcal R|\le r/5$ for large $r$. For each cell $C$ and
$s\in R\cup\{\infty\}$ choose $I_C(s)$ independently and uniformly
from the $2d_0$ directions of types II and III. Put $p_0=1/(2d_0)$.
If $s\notin\mathcal R$, assign $s$ to $I_C(s)$ at $C$. For
$s\in\mathcal R$ the value $I_C(s)$ plays no part in the construction.

\heading{Internal edges}
Let $F$ be the union of the copies of $J$ on the fibers. Denote by
$\mathcal D$ the set of lines in $R^2$ of slope in $\mathcal S$.
For each fiber at $P$ choose a uniform random injection
\[
    x\longmapsto\ell_x,\qquad
    \mathcal V_{C,P}\longrightarrow\{L\in\mathcal D:P\notin L\}.
\]
For each of the $|\mathcal S|$ slopes, exactly $r-1$ lines miss $P$,
so there are $|\mathcal S|(r-1)\ge r$ lines to choose from.
Make these choices independently over all fibers. In each cell $C$
let $H$ be the graph on $U_C$ of allowed edges between fibers.
Choose a spanning subgraph $H_*$ of $H$ minimizing $\alpha(H_*)$
subject to $F[U_C]\cup H_*$ being quadrilateral-free. Such a choice exists
since $F$ is quadrilateral-free. Break ties by a fixed ordering. The internal graph in $C$ is $F[U_C]\cup H_*$.

\heading{Outer edges}
For an arc $C\to C'$ write $B_{CC'}$ for the set $B$ in \eqref{outer}.
We specify these sets and the coordinates of the vertices.
Let $\delta$ be a nonsquare in $R$ and choose $\theta\in K$ with
$\theta^2=\delta$. Each element of $K$ has a unique expression
$X\theta+Y$ with $X,Y\in R$. For $l\in R$ define $L_l:K\to R$
by $L_l(X\theta+Y)=Y+lX$.

Fix a nontrivial additive character $\psi$ of $R$. For type II
put $L=r^{1/4}$ and for type III put $L=r^{32\eta}$. For each of
the two values of $L$ choose a set $\mathcal E\subset R$ of size $L$
such that for every $v\in R^\times$,
\begin{equation}\label{eq:ebias}
          \left|\frac1L\sum_{E\in\mathcal E}\psi(vE)\right|
                    \le L^{-1/2}\log r .
\end{equation}
The existence of the words $b(C)$ and the sets in \eqref{bias}
and \eqref{eq:ebias} is proved in Section~\ref{prelim}.

For each direction and each fiber choose a uniform random bijection
from the fiber to $R$. The image of a vertex is its \emph{parameter}
in that direction. On each grid line choose distinct $x_C\in R^\times$
for its $Q$ cells uniformly without replacement. This is possible
since $Q=r/5$. A cell has one such value for each direction.
We suppress the direction in the subscript. The injections, bijections,
labels, slope assignments and samples on distinct lines are mutually
independent. For each cell and direction we draw the remaining field
elements independently of one another and of all previous choices.

Fix a direction $i$ and an arc $C\to C'$ in this direction. We give
the coordinates $(a,V)$ of a vertex in the fiber at $(z,B_0)$ in $C$.
The same formula gives $(u,W)$ at $(z',B'_0)$ in $C'$ with the
choices at $C'$. The choices at a cell are used for all arcs in
this direction incident with the cell.

\smallskip
\textbf{Type I.}
In each cell choose $y_C$ uniformly in $R$ and $l_C$ uniformly in
$\LL$. Put $u_C=x_C\theta+y_C$. For a vertex with parameter $X$ put
\[
             a=u_C+z,\qquad V=X\theta+B_0-l_C X .
\]
Writing $l=l_C$ and $l'=l_{C'}$, set
\[
 B_{CC'}=\{(a,u)\in K^2:l\ne l',\ L_l(u),L_{l'}(a)\in\mathcal R_i\}.
\]
For fixed fibers with $(a,u)\in B_{CC'}$ there is exactly one
pair of parameters satisfying $V+W=au$. Indeed, applying
$L_{l'}$ to this equation gives
\begin{equation}\label{point}
             X=\frac{L_{l'}(au)-B_0-B'_0}{l'-l}.
\end{equation}
Conversely, this choice gives $L_{l'}(au-V)=B'_0$, so $W=au-V$
determines a unique parameter in the second fiber.

\smallskip
\textbf{Types II and III.}
Choose distinct elements $m_i\in R$ for the directions of these two
types. Define the invertible $R$-linear map $\Phi_i:R^2\to K$ by
\[
                    \Phi_i(z,B_0)=(z+m_iB_0)\theta+B_0.
\]
In each cell choose $e_C$ uniformly in the set $\mathcal E$ for
this type. For a vertex with parameter $t$ put
\[
             a=x_C(\theta+t),\qquad V=\Phi_i(z,B_0)+e_Ca .
\]
Let $B_{CC'}$ consist of the pairs $(a,u)\in K^2$ for which
\[
                \Phi_i^{-1}(u-e_C),\qquad
                \Phi_i^{-1}(a-e_{C'})
\]
are nonzero and have slopes permitted in direction $i$ at $C,C'$,
respectively. If $w$ is the parameter at $C'$, put
$t_0=t-e_{C'}/x_C$ and $w_0=w-e_C/x_{C'}$. Since
\[
      u-e_C=x_{C'}(\theta+w_0),\qquad a-e_{C'}=x_C(\theta+t_0),
\]
the slopes are those of $\Phi_i^{-1}(\theta+w_0)$ and
$\Phi_i^{-1}(\theta+t_0)$. Writing $P=(z,B_0)$ and
$P'=(z',B'_0)$, the equality $V+W=au$ becomes
\begin{equation}\label{eq:newmatch}
 \Phi_i(P)+\Phi_i(P')+e_Ce_{C'}=(a-e_{C'})(u-e_C)
                =x_Cx_{C'}(\theta+t_0)(\theta+w_0).
\end{equation}
For fixed fibers the coefficients of $\theta$ and $1$ determine
$t_0+w_0$ and $t_0w_0$. Thus at most two ordered pairs $(t,w)$
are possible. Either parameter determines the other.

\heading{Choice of the graph}
Let $G^0$ consist of the internal edges and all allowed outer
edges. For $j\in[k]$ let $G_j$ be the spanning subgraph of $G^0$
consisting of the internal edges and the outer edges of color $j$.
Disregard orientations in considering cycles and independent sets.
Among the quadrilateral-free spanning subgraphs of $G^0$ containing all
internal edges choose $G$ minimizing $\alpha(G)$.

In estimating $\alpha(G)$, we fix $\xi\ge0$ and assume
$\alpha(J)\le r^{0.615+\xi}$. Our aim is to show that
$\alpha(G)\le r^{3+\xi+70\eta+o(1)}$ with high probability.

\section{Preliminaries}\label{prelim}

All logarithms are natural unless a base is indicated.
Subscripts on $O$ and $\Omega$ indicate the dependence of the implicit constants.

\subsection{Additive characters}
\begin{proposition}[{\cite{LN}}]\label{finite}
Let $E$ be a finite field.
Let $h$ be a positive integer and $\chi$ a nontrivial additive
character of $E$. For $a,x\in E^h$ put $a\cdot x=\sum_{i=1}^h a_i x_i$.
The functions $x\mapsto\chi(a\cdot x)$, $a\in E^h$, form an
orthogonal basis for the complex functions on $E^h$. For each
$a\in E^h$ and every such function $f$,
\[
 \frac1{|E|^h}\sum_{x\in E^h}\chi(a\cdot x)=\ind_{\{a=0\}},\qquad
 \sum_{a\in E^h}\left|\sum_{x\in E^h}f(x)\chi(a\cdot x)\right|^2
      =|E|^h\sum_{x\in E^h}|f(x)|^2 .
\]
\end{proposition}

\subsection{Concentration of measure}
\begin{proposition}[Probability estimates {\cite{JLR}}]\label{prob}
Let $X$ be a real random variable with finite variance and put $\mu=\E(X)$.
For $u>0$,
\[
 \Prob(X\ge u)\le\mu/u\quad\text{if }X\ge0,\qquad
 \Prob(|X-\mu|\ge u)\le\operatorname{Var}(X)/u^2 .
\]
If $X$ is binomial, then for every $M\ge\mu$,
\[
 \Prob(X\le\mu/2)\le e^{-\mu/8},\qquad
 \Prob(X\ge2M)\le e^{-M/3}.
\]
\end{proposition}

\begin{proposition}[Hoeffding {\cite{Hoeff}}]\label{hoeff}
Let $h$ be a positive integer and let $a<b$ be real.
Let $X_1,\ldots,X_h$ be independent random variables in $[a,b]$
or a uniform sample without replacement from a finite list in $[a,b]$.
Put $\overline X=h^{-1}\sum_{i=1}^h X_i$.
For $u>0$,
\[
 \Prob\big(|\overline X-\E(\overline X)|\ge u\big)
       \le 2\exp\big(-2hu^2/(b-a)^2\big).
\]
For complex numbers of modulus at most one, the corresponding bound
is $4\exp(-hu^2/4)$, by considering the real and imaginary parts.
\end{proposition}

\begin{proposition}[McDiarmid {\cite{McD}}]\label{mcdiarmid}
Let $h$ be a positive integer and $X_1,\ldots,X_h$ independent
random variables. Let $f$ be a real function of $h$ arguments and
put $Z=f(X_1,\ldots,X_h)$. For each $i\in[h]$ let $c_i$ bound
the change in $f$ when only its $i$th argument is changed.
If $\sum_i c_i^2>0$, then for $u>0$,
\[
              \Prob(Z-\E(Z)\ge u)
                      \le \exp\left(-\frac{2u^2}{\sum_i c_i^2}\right).
\]
\end{proposition}

\subsection{Choice of the binary words and the sets of field elements}
Choose all bits of all words independently and uniformly. For two
cells the number of positions in which their words differ is binomial
of mean $D/2$. By Proposition~\ref{prob}, the probability that any
pair differs in fewer than $D/4$ positions is at most
$Q^4\exp(-D/16)=o(1)$.

To obtain the sets $\mathcal R_i$ of type I, select each element
of $R$ independently with probability $1/100$. For each selected
element choose one of the $d_0$ sets independently and uniformly
and put the element in that set. Each element belongs to a given
set with probability $p$. The size of the union is
binomial of mean $r/100$. By Proposition~\ref{prob}, it is at most
$r/20$ with high probability.

Fix $i$, distinct $x,x'\in R^\times$ and $y,y'\in R$. For $l\in\LL$
the two arguments $y+lx,y'+lx'$ coincide for at most one $l$.
Otherwise the two factors in \eqref{bias} are independent of mean
zero. The expectation of the average inside the absolute value is
therefore at most $1/|\LL|$ in absolute value. Each of the two
maps of $l$ is injective. Hence the average depends on at most
$2|\LL|$ independent choices, and changing one changes the average
by at most $2/|\LL|$. Applying Proposition~\ref{mcdiarmid} to
the average and its negative, the probability that \eqref{bias}
fails for these data is at most
\[
          2\exp\big(-|\LL|r^{-2\eta/3}/16\big).
\]
Since $|\LL|=r^\eta$, a union bound over at most $d_0r^4$ choices
proves the assertion.

For each of the two values of $L$ take a uniform sample of $L$
elements of $R$ without replacement. For $v\in R^\times$ the
mean of $\psi(vE)$ over $E\in R$ is zero by Proposition~\ref{finite}.
By Proposition~\ref{hoeff} the probability of a failure of
\eqref{eq:ebias} for some $v$ is at most
$4r\exp(-(\log r)^2/4)=o(1)$. Fix words and sets with all these
properties before making the random choices of the construction.

\subsection{The Lov\'asz local lemma}
\begin{proposition}[{\cite{AS}}]\label{local}
Let $\mathcal A$ be a finite family of events determined by
independent random variables. For $A\in\mathcal A$ let
$\Gamma(A)$ consist of the other events sharing a variable with $A$.
If there are numbers $0\le x_A<1$ such that
\begin{equation}\label{lll}
      \Prob(A)\le x_A\prod_{A'\in\Gamma(A)}(1-x_{A'})
                  \qquad(A\in\mathcal A),
\end{equation}
then with positive probability none of the events occurs.
\end{proposition}

\subsection{A weighted form of Tur\'an's theorem}
\begin{proposition}[Tur\'an {\cite{Tur}}]\label{prop:turan}
Let $a\ge1$ and let $J$ be a graph with $\alpha(J)\le a$.
For every $W\subseteq V(J)$,
\begin{equation}\label{turan}
                 2e_J(W)\ge |W|^2/a-|W|.
\end{equation}
If $w_x$ is a nonnegative integer for every $x\in V(J)$ and
$w=\sum_xw_x$, then
\begin{equation}\label{weighted}
              2\sum_{xy\in E(J)}w_xw_y\ge w^2/a-\sum_x w_x^2.
\end{equation}
\end{proposition}

To deduce \eqref{weighted} from \eqref{turan}, replace each $x$ by a
clique of order $w_x$ and join the cliques for $x,y$ completely
whenever $xy\in E(J)$. The resulting graph has independence number
at most $a$. Apply \eqref{turan} to its $w$ vertices and subtract
$2\sum_x\binom{w_x}{2}$ from both sides.

\subsection{Removing quadrilaterals by deleting edges}
We apply the following lemma first within cells and then to edges between cells.

\begin{lemma}\label{lem:delete}
Let $N$ be sufficiently large and let $G$ be a graph on at most $N$
vertices. Let $A,B$ partition $E(G)$ and let $\mathcal C$ be a family of
quadrilaterals in $G$, each having at least two edges in $A$. Suppose
each edge of $A$ lies in at most $(\log N)^9$ members of $\mathcal C$.
Let $a\ge1$, let $1\le l\le N$ be an integer and let
$G_1,\ldots,G_l$ be subgraphs of $G$ with $\alpha(G_i)\le a$
for all $i\in[l]$. There exists $A_*\subseteq A$ such that
$A_*\cup B$ contains no member of $\mathcal C$ and
\[
          \alpha(G_i-(A\setminus A_*))\le\lceil a(\log N)^{15}\rceil
                          \qquad(1\le i\le l).
\]
\end{lemma}

\begin{proof}
Include each edge of $A$ in $A_*$ independently with probability
$p=(\log N)^{-12}$. For a quadrilateral in $\mathcal C$ with $j$ edges in $A$
take the event that all $j$ edges remain and assign it the number
$2p^j$ in (\ref{lll}).

Put $u=\lceil a(\log N)^{15}\rceil$. For each $i\in[l]$ and each $u$-set
$W\subseteq V(G_i)$ spanning no edge of $G_i$ in $B$, let $m=e_{G_i}(W)$.
By Proposition~\ref{prop:turan}, $m\ge u(\log N)^{15}/4$. Take the event that
all $m$ edges are deleted and assign it the number $\exp(-pm/2)$.
The sum of these numbers over the at most $N^{u+1}$ choices is $o(1)$.

For an event determined by $v$ edges the product in (\ref{lll}) is at least
\[
                 (1-o(1))\exp\big(-4vp^2(\log N)^9\big).
\]
For a quadrilateral this tends to one. For a $u$-set, $v=m$ and the product
is at least $\exp(-o(pm))$, whereas the event has probability at most
$\exp(-pm)$. Thus \eqref{lll} holds, and Proposition~\ref{local} gives the required set $A_*$.
\end{proof}

\section{Independent sets inside a cell}\label{sec:internal}

Each fiber
induces a copy of $J$, so an independent set meets it in at most
$r^{0.615+\xi}$ vertices. We now bound the number of vertices
of an independent set in a whole cell.

\subsection{Independent sets in random induced subgraphs}

\begin{lemma}\label{lem:selection}
Let $\nu>0$ be fixed and let $L$ be a graph with at most
$r^\nu$ vertices. Suppose that for some $A,T\ge1$ and every set
$W\subseteq V(L)$ of size at least $T$,
\[
 e_L(W)\ge |W|^2/A .
\]
Let $0<p\le 1$ and let $U\subseteq V(L)$ be random.
Suppose that for every $Z\subseteq V(L)$ we have
$\Prob(Z\subseteq U)\le p^{|Z|}$. Then, except with probability at most
$\exp(-(\log r)^2)$,
\[
 \alpha(L[U])=O\big(A(\log r)^2+pT\big).
\]
The implied constant depends only on $\nu$.
\end{lemma}

\begin{proof}
Fix an ordering of $V(L)$. Given an independent set $I$ of $L$,
start with $W=V(L)$ and $B=\varnothing$. While $|W|\ge T$,
take the first vertex $v$ of maximum degree in $L[W]$.
If $v\notin I$, delete $v$ from $W$. If $v\in I$, add $v$
to $B$ and delete $v$ and all its neighbors from $W$.
Each addition to $B$ removes at least $|W|/A$ vertices from
$W$ by the degree assumption. Thus $|B|=O(A\log r)$.
At termination $I\subseteq B\cup W$, and $B$ determines $W$
since at every step the chosen vertex belongs to $I$ if and only
if it belongs to $B$. Thus for some constant $c=c(\nu)$ there
are at most $\exp(c A(\log r)^2)$ possible final sets $W$.

Put $s=\lceil (c+1)A(\log r)^2+\mathrm e^2pT\rceil$.
For any one of these final sets,
\[
 \Prob(|W\cap U|\ge s)\le \binom{|W|}{s}p^s
 \le (\mathrm e pT/s)^s\le \exp(-s).
\]
The union bound and $|I|\le |B|+|W\cap U|$ for $I\subseteq U$
prove the lemma.
\end{proof}

\subsection{A density estimate for pairs of points and lines}
Let $\Gamma$ be the graph on the pairs $(P,L)$ with $P\in R^2$,
$L\in\mathcal D$ and $P\notin L$. Join $(P,L)$ and $(P',L')$ if
$P\in L'$, $P'\in L$ and the slope of $PP'$ belongs to $\mathcal S$.
Put $b=1+2\log_2 r$. We claim that every $W\subseteq V(\Gamma)$
with $|W|\ge b^2r^3$ satisfies
\begin{equation}\label{eq:cell-density}
              e_\Gamma(W)\ge\frac{|W|^2}{640b^2r^2}.
\end{equation}
For $P\in R^2$ let $\mathcal D_P=\{L:(P,L)\in W\}$ and
$m_P=|\mathcal D_P|$. Since $m_P\le r^2$, the positive values of
$m_P$ fall into at most $b$ intervals $[m,2m)$ with $m$ a power
of two. For one such $m$ the set $X=\{P:m\le m_P<2m\}$ satisfies
\[
                 2m|X|\ge\sum_{P\in X}m_P\ge |W|/b\ge br^3.
\]
The bound $m_P\le r^2$ gives $|X|\ge br$. For any given slope, its $r$ parallel
lines partition $X$. By Cauchy--Schwarz the number of ordered
pairs of distinct points of $X$ on these lines is at least
$|X|^2/r-|X|$. Thus at least
\[
         |\mathcal S|\big(|X|^2/r-|X|\big)\ge (1-o(1))|X|^2/10
\]
ordered pairs have slope in $\mathcal S$.

For $P\in X$ and $P'\in R^2$ let $n(P,P')$ be the number of
lines of $\mathcal D_P$ through $P'$. Each line contains $r$ points
and two distinct lines meet in at most one point. Hence
\[
 \sum_{P'\in R^2} n(P,P')=rm_P,\qquad
 \sum_{P'\in R^2} n(P,P')^2\le rm_P+m_P(m_P-1).
\]
It follows that
\[
        \sum_{P'\in R^2}\big(n(P,P')-m_P/r\big)^2\le rm_P.
\]
For each $P\in X$ at most $4r^3/m_P$ points $P'$ satisfy
$n(P,P')<m_P/(2r)$. Excluding such pairs in either order
removes at most $8r^3|X|/m=o(|X|^2)$ ordered pairs. For large $r$,
at least $|X|^2/20$ ordered pairs with slope in $\mathcal S$ remain.
Each gives $n(P,P')n(P',P)$ ordered edges of $\Gamma[W]$. Thus
\[
       2e_\Gamma(W)\ge\frac{|X|^2}{20}\left(\frac m{2r}\right)^2
                     \ge\frac{|W|^2}{320b^2r^2},
\]
proving \eqref{eq:cell-density}.

\subsection{The independence number in a cell}
\begin{lemma}\label{lem:flagalpha}
Let $H$ be the graph of allowed edges between different fibers
of a cell. With probability tending to one, $\alpha(H)\le r^{2+\eta/4}$
in every cell.
\end{lemma}

\begin{proof}
In a fixed cell $C$ put
\[
                    U=\{(P_x,\ell_x):x\in U_C\}.
\]
The lines assigned within each fiber are distinct, so
$x\mapsto(P_x,\ell_x)$ is an isomorphism from $H$ to $\Gamma[U]$.

For each $P$, the $r$ lines assigned to its fiber form a uniform
$r$-subset of the $|\mathcal S|(r-1)$ available lines. For any positive integer $h$, the probability that these lines
include $h$ prescribed distinct lines is at most
\[
       \left(\frac r{|\mathcal S|(r-1)}\right)^h\le(12/r)^h.
\]
These choices are independent over the fibers. Thus
$\Prob(Z\subseteq U)\le (12/r)^{|Z|}$ for every $Z\subseteq V(\Gamma)$.
As $|V(\Gamma)|\le r^4$, Lemma~\ref{lem:selection} with
$A=640b^2r^2$, $T=b^2r^3$ and $p=12/r$ gives
\[
               \alpha(H)=O\big(r^2(\log r)^4\big)\le r^{2+\eta/4}
\]
except with probability at most $\exp(-(\log r)^2)$.
There are at most $r^2$ cells, so the union bound proves the lemma.
\end{proof}

\section{Removing quadrilaterals inside a cell}\label{sec:cellcycles}

In a cell $C$, let $H$ be the graph of allowed edges between its fibers.
Within this cell write $F$ for the union of its copies of $J$.
Let $K_0=\lceil 100\log r\rceil$.

\begin{lemma}\label{lem:cellcycles}
With probability tending to one, every cell satisfies
$\Delta(H)\le rK_0$, and each edge of $H$ is in at most
$8K_0^2$ quadrilaterals of $F\cup H$. Moreover, the graph $H_*$ of retained edges
satisfies $\alpha(H_*)\le r^{2+\eta/2}$ in every cell.
\end{lemma}

\begin{proof}
We show first that, with probability tending to one, the following
inequalities hold simultaneously for all cells $C$, all points $P,P'$
and all nonvertical lines $L,L'$ in the plane of each cell.
\begin{align}
 \big|\{x\in U_C:P_x=P,\ P'\in\ell_x\}\big|&\le K_0,\label{eq:pointmult}\\
 \big|\{x\in U_C:\ell_x=L,\ P_x\in L'\}\big|&\le K_0.\label{eq:linemult}
\end{align}
For \eqref{eq:pointmult}, at most one of the $r-1$ available lines
of any given slope in $\mathcal S$ missing $P$ contains $P'$. Sampling without
replacement makes the probability that $K_0$ prescribed vertices
all receive lines through $P'$ at most $(r-1)^{-K_0}$.
For \eqref{eq:linemult}, each of the $r$ points on $L'$ contributes
at most one vertex, independently of the other points. The probability
of a contribution is at most
$r/(|\mathcal S|(r-1))\le12/r$.
Thus the probability of failure for either fixed choice is at most
\[
 \binom{r}{K_0}\left(\frac{12}{r}\right)^{K_0}
 \le \left(\frac{12\mathrm e}{K_0}\right)^{K_0}.
\]
There are at most $2r^6$ choices, so the union bound proves the
claim. For each vertex $x$, every neighbor in $H$ has its point on
$\ell_x$ and its line through $P_x$. Summing \eqref{eq:pointmult}
over the $r$ points of $\ell_x$ gives at most $rK_0$ neighbors of $x$.

Fix an edge $xy$ of $H$ and count the quadrilaterals $xyzwx$
in $F\cup H$. Each edge of $F$ has both endpoints over the
same point, whereas the endpoints of an edge of $H$ lie over
different points. Hence every such quadrilateral has at least two edges of
$H$. Also $\ell_x\ne\ell_y$, since $P_x\in\ell_y$ and
$P_x\notin\ell_x$.

\emph{Four edges of $H$.}
If $P_x\ne P_z$ and $\ell_x\ne\ell_z$, then both $P_y,P_w$
are the intersection of $\ell_x,\ell_z$, and both
$\ell_y,\ell_w$ are the line through $P_x,P_z$.
This contradicts the distinctness of the pairs $(P_y,\ell_y)$
and $(P_w,\ell_w)$.
If $P_x=P_z$, then $\ell_x\ne\ell_z$ and $P_y=P_w$.
There are at most $K_0$ choices for each of $z,w$ by
\eqref{eq:pointmult} since $\ell_z$ contains $P_y$ and
$\ell_w$ contains $P_x$.
If $\ell_x=\ell_z$, then $P_x\ne P_z$ and
$\ell_y=\ell_w$. In this case $P_z\in\ell_y$ and
$P_w\in\ell_x$, so \eqref{eq:linemult} gives at most $K_0$
choices for each of $z,w$.

\emph{Three edges of $H$.}
If $zw\in E(F)$, then $P_z=P_w$ is the intersection of
$\ell_x,\ell_y$, so \eqref{eq:pointmult} gives at most $K_0^2$
choices for $(z,w)$.
If $wx\in E(F)$, then $P_w=P_x$ and $\ell_z$ is the line
through $P_x,P_y$. Since $P_z\in\ell_y$, there are at most
$K_0$ choices for $z$ by \eqref{eq:linemult}. For each such
$z$, the line $\ell_w$ contains $P_z$, giving at most $K_0$
choices for $w$ by \eqref{eq:pointmult}. The same bound holds
when $yz\in E(F)$ by exchanging $x$ and $y$.

\emph{Two edges of $H$.}
If $zw\in E(H)$, then $P_z=P_y$ and $P_w=P_x$, giving at
most $K_0^2$ choices by \eqref{eq:pointmult}.
If $wx\in E(H)$, then $P_w=P_y$, so there are at most $K_0$
choices for $w$ by \eqref{eq:pointmult}. For each $w$, the
distinct vertices $y,w$ have at most one common neighbor $z$
in $F$, since $F$ is quadrilateral-free. The case $yz\in E(H)$
is symmetric.

In total the edge $xy$ is in at most $8K_0^2$ quadrilaterals.
By Lemma~\ref{lem:flagalpha} of Section~\ref{sec:internal} we may assume in addition that
$\alpha(H)\le r^{2+\eta/4}$ in every cell. Apply
Lemma~\ref{lem:delete} to $F\cup H$ with $A=E(H)$, $B=E(F)$,
$G_1=H$ and $a=r^{2+\eta/4}$, taking all its quadrilaterals.
Indeed, each has at least two edges in $A$, and
$8K_0^2\le(\log N)^9$ for large $r$.
Write $H'$ for the spanning subgraph of $H$ formed by the retained
edges. Since $F\cup H'$ is quadrilateral-free, the choice of $H_*$ gives
\[
 \alpha(H_*)\le\alpha(H')\le\lceil r^{2+\eta/4}(\log N)^{15}\rceil
 \le r^{2+\eta/2}.
\]
\end{proof}

Since each fiber has $r$ vertices, $\Delta(F)\le r-1$. With high
probability every cell therefore has internal maximum degree at most
$r-1+rK_0\le2rK_0$. Every independent set meets each fiber in at most
$r^{0.615+\xi}$ vertices and each cell in at most $r^{2+\eta/2}$ vertices.

\section{Quadrilaterals containing outer edges}\label{cycles}

\subsection{Choosing a subgraph by labeling the vertices}
We use the following form of the result of Balodis, Ben-David,
G\"o\"os, Jain and Kothari~\cite{BB}.

\begin{proposition}[Cheung, Hatami, Hatami and Hosseini {\cite[Theorem~11]{CH}}]\label{biclique}
For every sufficiently large integer $v$ there is a graph on at most
$2^{O(v^4\log^3 v)}$ vertices with chromatic number at least
$2^{\Omega(v^2)}$ whose edges can be partitioned into at most
$2^{O(v\log^4 v)}$ bicliques.
\end{proposition}

\begin{lemma}\label{lem:labels}
Let $N$ be a sufficiently large integer and put
$k=\lceil\exp((\log N)^{3/4})\rceil$. In a graph $G$ on at most $N$
vertices, orient and color some edges with colors in $[k]$. For $j\in[k]$ let $G_j$
be the spanning subgraph of uncolored edges and edges of color $j$,
and put $a=\max_{j\in[k]}\alpha(G_j)$. There is a spanning subgraph
containing every uncolored edge, of independence number $O(ka\log^2 N)$,
and containing no quadrilateral of
colored edges in which each opposite pair has the same color and
exactly one edge of each pair is directed along the quadrilateral.
\end{lemma}

\begin{proof}
If $V(G)=\varnothing$, take $G$ itself. Otherwise $a\ge1$.
Put $v=\lceil(\log N)^{3/5}\rceil$. By Proposition~\ref{biclique}
there is a graph on at most $2^{O(v^4\log^3 v)}$ vertices with
chromatic number at least $2^{\Omega(v^2)}>N^4$ whose edges
can be partitioned into at most $2^{O(v\log^4 v)}\le k$
bicliques for all sufficiently large $N$.

Some nonempty induced subgraph $J_0$ has
$\alpha(J_0)\le |V(J_0)|/N$. Otherwise, successively removing an
independent set of more than a $1/N$ fraction of the remaining
vertices gives a proper coloring with $O(Nv^4\log^3v)<N^4$ colors.
Put $M=N^3$. Choose a map $\phi:[M]\to V(J_0)$ by taking its values
independently and uniformly. Let $J$ be the graph on $[M]$ in which
$x,y$ are adjacent if and only if $\phi(x),\phi(y)$ are adjacent
in $J_0$. The biclique partition restricts to $J_0$ and hence
induces a biclique partition of $J$.

An independent set of $J_0$ misses at least one side of each biclique.
Conversely, deleting one side of every biclique leaves an independent
set. Thus every independent set of $J$ is contained in the inverse
image under $\phi$ of one of at most $2^k$ independent sets of $J_0$.
Each such inverse image has expected size at most $M/N$.
By Proposition~\ref{prob}, the probability that any has size greater
than $2M/N$ is at most $2^k\exp(-M/(3N))=o(1)$.
Fix $J$ with $\alpha(J)\le2M/N$. For $j\in[k]$ let $(P_j,Q_j)$
be the classes of the $j$th biclique of $J$, using empty classes for
unused indices.

Assign each vertex $x$ of $G$ a label $\omega(x)\in V(J)$.
Keep every uncolored edge. Keep a directed edge $xy$ of color $j$
if $\omega(x)\in P_j$ and $\omega(y)\in Q_j$.
Suppose a quadrilateral as in the lemma remains. Let $i,j$ be the
colors of the two pairs of opposite edges. The second pair
joins the two tails and the two heads, respectively, of the first pair. This is impossible if $i=j$. Otherwise there is a
label in $P_i\cap P_j$ and a label in $Q_i\cap Q_j$. The edge of
$J$ between these labels belongs to two bicliques, a contradiction.

To choose the labels let $L$ be the graph on $V(G)\times V(J)$ in
which $(x,u)$ and $(y,u')$ are adjacent if $xy$ is an edge kept by
assigning $u$ to $x$ and $u'$ to $y$. For $W\subseteq V(L)$,
$x\in V(G)$ and $j\in[k]$, put
\[
 W_x=\{u:(x,u)\in W\},\quad
 w_j(x)=\min\{|W_x\cap P_j|,|W_x\cap Q_j|\},\quad
 w=\sum_{x,j}w_j(x).
\]
Deleting the smaller intersection for each $j$ from $W_x$ leaves
an independent set of $J$. Consequently $w\ge |W|-2M$.
For each $xy\in E(G_j)$ we count at least $w_j(x)w_j(y)$ edges
of $L[W]$ between the two sets over $x,y$. For uncolored edges
choose an arbitrary orientation and count only labels in $P_j,Q_j$
in that order. No edge is counted for two different $j$, by the
biclique partition. By (\ref{weighted}) and Cauchy--Schwarz,
\[
  2e_L(W)\ge \frac{1}{a}\sum_j\left(\sum_x w_j(x)\right)^2
                   -\sum_{x,j}w_j(x)^2
          \ge \frac{w^2}{ka}-Mw\ge\frac{|W|^2}{8ka}
                    \quad\text{if }|W|\ge 10kaM.
\]
Choose one independent uniform label per vertex of $G$ and put
$U=\{(x,\omega(x)):x\in V(G)\}$. For any $Z\subseteq V(L)$,
$\Prob(Z\subseteq U)\le M^{-|Z|}$. Apply Lemma~\ref{lem:selection}
with $r$ there equal to $N$, $A=16ka$, $T=10kaM$ and $p=1/M$.
For some choice $\alpha(L[U])=O(ka\log^2 N)$. The graph $L[U]$
is isomorphic to the retained subgraph of $G$.
\end{proof}

\subsection{Counting and removing quadrilaterals}
Recall that $G_j$ contains all the internal edges and the outer
edges of color $j$ in $G^0$.

\begin{lemma}\label{outercycles}
With high probability
\[
             \alpha(G)=O\!\left(k(\log N)^{17}\max_{j\in[k]}\alpha(G_j)\right).
\]
\end{lemma}
\begin{proof}
Fix a grid line in direction $i$. Consider a vertex over
$(z,B_0)$ in a cell $C$ on the line. Its coordinates
$(a,V)$ in direction $i$ determine it uniquely among the vertices
of $G^0$ on this line. Indeed, the coefficient of $\theta$ in $a$
determines $x_C$ and hence $C$, since the $x_C$ on the line are distinct.
In type I, $z=a-u_C$, $B_0=L_{l_C}(V)$ and the coefficient of
$\theta$ in $V$ gives the parameter. In types II and III,
$t=a/x_C-\theta$ and $(z,B_0)=\Phi_i^{-1}(V-e_Ca)$.

If two distinct vertices $x,x'$ with coordinates $(a,V),(a',V')$
have a common outer neighbor with coordinates $(u,W)$ on this line, then
\[
                   V-V'=(a-a')u,\qquad W=au-V .
\]
Since $a=a'$ would give $V=V'$, these equations determine $(u,W)$.
Suppose now that $x,x'$ are in the same cell $C$ and write
$P_x=(z,B_0)$ and $P_{x'}=(z',B'_0)$. We claim that
\begin{equation}\label{slope}
          P_x\ne P_{x'}\quad\text{and the slope of }P_xP_{x'}
                 \text{ is permitted at }C\text{ in direction }i.
\end{equation}
In type I, $a-a'=z-z'\ne0$ and the slope is
\[
 \frac{L_{l_C}(V)-L_{l_C}(V')}{z-z'}=L_{l_C}(u)\in\mathcal R_i.
\]
In types II and III, $\Phi_i(P_x-P_{x'})=(a-a')(u-e_C)$.
Here $a-a'\in R^\times$ and the slope of $\Phi_i^{-1}(u-e_C)$
is permitted at $C$ by the edge rule. This proves \eqref{slope} in all cases.

\medskip
\textbf{Four outer edges.}
By Lemma~\ref{lem:arcs} at most two directions occur in a quadrilateral.
If all four arcs have the same direction, they lie on one grid
line, contradicting uniqueness of the common neighbor.
If there are two directions, the displacements in each sum to zero,
so each occurs twice. If equal directions are consecutive, two opposite
vertices in the same cell have common outer neighbors in both directions.
By (\ref{slope}) the slope of the same pair of points is permitted in
two directions at this cell, a contradiction. Otherwise the cells form
a parallelogram. In traversing the quadrilateral, opposite edges have the same
color and one is traversed forward and the other backward, by translation
invariance of the arcs.

\medskip
\textbf{One or three outer edges.}
One arc cannot return to its starting cell. Three arcs returning to
their starting cell lie on one grid line by Lemma~\ref{lem:arcs},
since displacements in two distinct directions sum to zero only if
they do so separately. The three successive outer edges have the
same label $e$, since each vertex has just one label in this direction.
By \eqref{outer}, the $e$th bit changes at each step, so the last
cell differs from the first.

\medskip
\textbf{Two consecutive outer edges.}
Let $xyz$ be the complementary path of internal edges.
The vertices $x,z$ have a common outer neighbor, so by \eqref{slope}
we have $P_x\ne P_z$ and the slope of $P_xP_z$ is permitted in the
direction of the two outer edges. If both internal edges join different
fibers, then $P_x,P_z\in\ell_y$. Otherwise $P_y=P_x$ or $P_y=P_z$,
and the internal edge joining different fibers has endpoints over
$P_x$ and $P_z$. In either case $P_xP_z$ has slope in $\mathcal S$,
a contradiction since no slope in $\mathcal S$ is permitted.

\medskip
\textbf{Two opposite outer edges.}
Put $h=\lceil(\log r)^4\rceil$. We show that with high probability
each outer edge is on at most $2h^2$ such quadrilaterals.
In $G^0$ fix all random choices except the parameter bijections. For two vertices $x,y$ in cells
joined by an arc, reveal their parameters in its direction. Suppose
$xy$ is an outer edge. Let $A_x,A_y$ be the internal neighborhoods of
$x,y$, respectively. Put $a=2rK_0$. By Lemma~\ref{lem:cellcycles}
we may assume that both neighborhoods have size at most $a$.
The quadrilaterals in question correspond to the outer edges between $A_x$
and $A_y$.

For a given matching of $h$ pairs between $A_x$ and $A_y$, the
probability that all its pairs are edges is at most $2^h(2/r)^{2h}$.
Indeed (\ref{point}) and (\ref{eq:newmatch}) give at most two pairs of
parameters for each pair of fibers. For each choice we reveal the
prescribed parameters successively, with at least $r-2h-1\ge r/2$
values left in any bijection. For $h$ pairs with a common endpoint
reveal its parameter first. Each other endpoint has at most one
possible parameter, giving probability at most $(2/r)^h$.

There are at most $a^{2h}/h!$ matchings and $2a\binom ah$ choices
of $h$ pairs with a common endpoint. Thus the probability that
either configuration occurs is at most
\[
       \frac{(8a^2/r^2)^h}{h!}+2a\frac{(2a/r)^h}{h!}
              =o(r^{-12}),
\]
since $a/r=O(\log r)$ and $h!\ge(h/\mathrm e)^h$.
There are at most $N^2\le r^{10}$ choices of $x,y$. In the absence
of both configurations, the endpoints of a maximal matching cover
all the edges between $A_x$ and $A_y$. There are fewer than $2h$
such endpoints, each of degree less than $h$ between these sets.
This proves the claim.

Apply Lemma~\ref{lem:delete} with $A$ the outer edges, $B$ the
internal edges, and $\mathcal C$ the quadrilaterals with two opposite
outer edges. Since $2h^2\le(\log N)^9$ for large $r$, we can delete outer
edges to remove all these quadrilaterals so that the resulting
subgraphs $G'_j$ of $G_j$ satisfy
\[
 \max_{j\in[k]}\alpha(G'_j)\le
 \left\lceil(\log N)^{15}\max_{j\in[k]}\alpha(G_j)\right\rceil .
\]
All remaining quadrilaterals are parallelograms of
the form described above. Apply Lemma~\ref{lem:labels} to the
remaining graph, with the internal edges uncolored and each outer
edge oriented and colored as its arc. This removes all remaining
quadrilaterals and keeps every internal edge.
The resulting spanning subgraph is quadrilateral-free, so the choice
of $G$ gives
\[
 \begin{aligned}
 \alpha(G)
   &=O\!\left(k(\log N)^2
     \left\lceil(\log N)^{15}\max_{j\in[k]}\alpha(G_j)\right\rceil\right)\\
   &=O\!\left(k(\log N)^{17}\max_{j\in[k]}\alpha(G_j)\right).
 \end{aligned}
\]
\end{proof}

\section{Lines of type I}\label{sec:typeI}

Fix a direction $i\in[d]$, a grid line in this direction and a
color $j\in[k]$. The following definitions apply to all three
types of directions. A fiber on the line is a fiber in one of
its cells. Here and in the next two sections $P$ denotes a
fiber, including its cell in the index.

For each fiber $P$ put
\[
                \Omega_P=\{(h,e)_P:h\in R,\ e\in[D]\}.
\]
In direction $i$ a vertex of $P$ with parameter $h$ and label $e$
is assigned the pair $(h,e)_P$. The parameter is denoted by $X$ for
type I and by $t$ for types II and III. Define an auxiliary graph on
$\bigcup_P\Omega_P$ by joining two pairs if their parameters and
labels give an allowed outer edge of color $j$ by \eqref{outer}
and Section~\ref{parameters}. This graph is determined by the
choices at the cells and the slopes, independently of the
parameter bijections and the vertex labels.

For each fiber $P$ choose a set $C_P\subseteq\Omega_P$.
For two fibers $P,P'$ with both sets nonempty let $p_{PP'}$ be
the probability that independent uniform elements of $C_P$ and
$C_{P'}$ are adjacent in the auxiliary graph. Put $p_{PP'}=0$
if either set is empty. In particular, $p_{PP'}=0$ for fibers
in the same cell. In sums over pairs of fibers we count ordered
pairs, both drawn from the specified collection. Put
\[
 \rho=\eta/1000,\qquad H_0=\lceil1000/\rho\rceil,\qquad
 \epsilon_0=10^{-6},\qquad \sigma=r^{-\rho}.
\]

If $|C_P|\ge(1-\epsilon_0)Dr$, put
\[
 B_P=\{h\in R:|\{e\in[D]:(h,e)_P\notin C_P\}|>D/10\}.
\]
Counting missing pairs gives $|B_P|\le10\epsilon_0r\le r/50$.

Let $H$ be the graph on the cells of the line given by the arcs
of color $j$, ignoring their orientations. Let $A=A_H$.
Suppose that $P,P'$
lie in adjacent cells $C,C'$ of $H$ and that $B_P,B_{P'}$ are
defined. Let $\mathcal P$ be any set of pairs
$(h,h')\in(R\setminus B_P)\times(R\setminus B_{P'})$
whose coordinates satisfy the last two conditions of \eqref{outer} for
the arc, reading the coordinates in the order of its orientation.
Then
\begin{equation}\label{eq:pairweight}
                      p_{PP'}\ge\frac{|\mathcal P|}{(Dr)^2}.
\end{equation}
Indeed, $b(C)$ and $b(C')$ differ in at least $D/4$ positions.
For each $(h,h')\in\mathcal P$, at most $D/10$ labels are
missing at each end. Since $D/4>2D/10$, some label $e$ with
$b_e(C)\ne b_e(C')$ gives adjacent pairs $(h,e)_P\in C_P$
and $(h',e)_{P'}\in C_{P'}$. Distinct parameter pairs give
distinct ordered edges, proving \eqref{eq:pairweight}.

For nonnegative integers $f_C$ indexed
by the cells put $M=\sum_C f_C$. By \eqref{weighted},
\begin{equation}\label{eq:arcweight}
   \sum_{C,C'}A_{CC'}f_Cf_{C'}\ge
          M^2/\alpha(H)-\sum_C f_C^2 .
\end{equation}
We show that if the sets $C_P$ contain nearly all of $\Omega_P$
and yet $\sum_{P,P'}p_{PP'}$ is small, then the choices at many
cells on the line are restricted.

For type I a \emph{system of lists} assigns to every row $(C,z)$
of the line a subset of $(K\setminus R)\times\LL$, the possible
values of $(u_C,l_C)$. For types II and III we assign to each cell
a subset of $R^\times\times\mathcal E$, the possible values of
$(x_C,e_C)$ in that direction. The
\emph{width} of a system is the maximum of the sizes of its lists
divided by the size of the corresponding set of possible values.
We say a system covers a row or a cell if the actual pair at that
row or cell belongs to its list.

\begin{lemma}\label{lem:typeI}
On a line of type I let $s,f$ be positive integers. Put $n=sf$
and suppose that $s\ge r^{0.501}$ and $n\ge r^{1.379}$.
There is a family of
$\exp(o(s))$ systems of lists of width at most $r^{-\rho}$,
fixed before the random choices in the construction, with the
following property.

Select $f$ fibers in each of $s$ cells.
Suppose
\[
       |C_P|\ge(1-\epsilon_0)Dr\quad\text{for each selected }P,
       \qquad \sum_{P,P'}p_{PP'}\le n^2r^{-2-3\rho}.
\]
Then some system covers the rows of all but at most
$n/(10H_0)$ selected fibers.
\end{lemma}

\begin{proof}
Let $M$ denote the number of remaining fibers, initially $M=n$.
As long as $M>n/(10H_0)$ we construct lists covering the rows
of at least $\sigma M$ remaining fibers and remove all fibers
in the rows thus covered.

For a cell $C$ and $z,B_0\in R$, write $P=(C,z,B_0)$ for the
fiber at $(z,B_0)$ in $C$. For a pair $P=(C,z,B_0)$ and
$P'=(C',z',B'_0)$ put
\[
 a=u_C+z,\qquad l=l_C,\qquad u=u_{C'}+z',\qquad l'=l_{C'}.
\]
If one value of $l$ occurs at least $\sigma M$ times, take all
pairs with that value at every row. These lists have width
$r^{-\eta}$. Otherwise at most $\sigma M^2$ pairs have
$l=l'$.

\heading{The slope conditions}
Let $\Lambda$ count ordered pairs of the $M$ fibers with
\[
    A_{CC'}=1,\qquad l\ne l',\qquad
    L_l(u),L_{l'}(a)\in\mathcal R_i .
\]
Write $\Lambda_0$ for the number satisfying just $A_{CC'}=1$.
By \eqref{eq:arcweight}, $\Lambda_0\ge M^2/\alpha(H)-fM$.
Since $f/M\le10H_0/s$ and $\alpha(H),1/p=r^{o(1)}$, we have
$p^2 \Lambda_0\ge1000\sigma M^2$.

Suppose first that $\Lambda<100\sigma M^2$. Including pairs with
$l=l'$ gives at most $101\sigma M^2$ pairs. Recall that
$I_i$ is the indicator of $\mathcal R_i$ and $Z_i=I_i-p$.
For an ordered pair of fibers put
\[
 W(P,P')=A_{CC'} Z_i(L_l(u))\,\frac{I_i(L_{l'}(a))+p}{2}.
\]
Interchanging $P$ and $P'$ interchanges the two slope conditions.
Thus
\[
 \sum_{P,P'}A_{CC'} I_i(L_l(u)) I_i(L_{l'}(a))
      =p^2 \Lambda_0+2\sum_{P,P'}W(P,P')\le101\sigma M^2.
\]
The average of $W(P,P')$ has absolute value at least $40\sigma$.
Since $|W(P,P')|\le1$, for at least $10\sigma M$ choices of $P$
its average over $P'$ has absolute value at least $10\sigma$.

Take $t_0=\lceil r^{8\rho}\rceil$ independent uniform samples
of $P'$ from the $M$ fibers. The probability of sampling the
same cell twice is at most $t_0^2 f/M=o(1)$.
In $W(P,P')$ the first fiber enters only through $C,a,l$.
By Proposition~\ref{hoeff}, with probability $1-o(1)$ the sample
averages differ from the true averages by at most $\sigma$ for
every $C,a,l$ simultaneously. Indeed there are only polynomially
many choices and $t_0\sigma^2\ge r^{6\rho}$. Fix such a sample
with distinct cells. At each row $(C,z)$ list all pairs
$(u_*,l)\in(K\setminus R)\times\LL$ for which the sample average
at $a=u_*+z$ has absolute value at least $5\sigma$.

For fixed $C,a$ the mean square of the sample average over
$l\in\LL$ is at most $1/t_0+r^{-\eta/3}$. Indeed, for a sampled
fiber $P'$, the only factor depending on $l$ is
\[
          Z_i(L_l(u))=Z_i(y_{C'}+z'+lx_{C'}).
\]
For two different samples the coefficients of $l$ are distinct
and nonzero, so \eqref{bias} bounds the absolute value of the
average of their product by $r^{-\eta/3}$. The diagonal terms
contribute at most $1/t_0$. Hence the width is at most
\[
                 \frac{1/t_0+r^{-\eta/3}}{25\sigma^2}
                        = O(r^{-6\rho}).
\]
These lists cover the rows of at least $10\sigma M$ fibers and
are determined by the sampled values $(C',u,l')$.

\heading{The parameter determined by a pair of fibers}
Suppose now that $\Lambda\ge100\sigma M^2$. Fix a cell $C$ and two
distinct values $l,l'\in\LL$. For $P'=(C',z',B'_0)$ write
$u=u_{C'}+z'$. Let $\mathcal T(C,l,l')$ consist of the fibers
$P'$ among the $M$ fibers such that
\[
       A_{CC'}=1,\qquad l_{C'}=l',\qquad
                         L_l(u)\in\mathcal R_i .
\]
Write $\mathcal T=\mathcal T(C,l,l')$ and $m_0=|\mathcal T|$.
For fixed $P=(C,z,B_0)$ with $l_C=l$, the remaining slope
condition $L_{l'}(a)\in\mathcal R_i$ at $a=u_C+z$ holds for
all or none of $\mathcal T$. When $m_0>0$, for every $a\in K$
let $\mu_a$ be the distribution of $L_{l'}(au)-B'_0$ for uniform
$P'\in\mathcal T$. Put $\kappa(a)=r\sum_{v\in R}\mu_a(v)^2$.
Then
\begin{equation}\label{eq:typeI-mean}
    \kappa(a)\ge1,\qquad |K|^{-1}\sum_{a\in K}(\kappa(a)-1)\le r/m_0 .
\end{equation}
The first inequality is Cauchy--Schwarz. For the second, distinct
fibers have distinct $(u,B'_0)$, by distinctness of the $x_{C'}$.
Two distinct fibers with the same $u$ give different values of
$L_{l'}(au)-B'_0$. For distinct values of $u$ the equality of these expressions
is a nonconstant affine linear equation over $R$ in $a\in K$,
satisfied for a fraction $1/r$ of the choices. Equal fibers
contribute $r/m_0$ to the average of $\kappa(a)$, proving
\eqref{eq:typeI-mean}.

We construct lists of width at most $r^{-0.35}$ covering every
row $(C,z)$ for which, with $l=l_C$ and $a=u_C+z$, some
$l'\in\LL\setminus\{l\}$ gives
\begin{equation}\label{eq:typeI-bad}
                  m_0\ge Mr^{-3\eta},\qquad \kappa(a)>2 .
\end{equation}
We use the same sample of fibers for all the sets
$\mathcal T(C,l,l')$.

Let $t=\lceil\sqrt r\,(\log r)^2\rceil$, and take independent
samples $X_1,\ldots,X_t$ from a distribution $\mu$ on $R$.
For $Q_\mu=r\sum_v\mu(v)^2$, the random variable
\[
       Z=\frac r{\binom t2}\sum_{b<c}\ind_{X_b=X_c}
\]
has mean $Q_\mu$. Disjoint pairs of indices give independent
summands, and two distinct pairs sharing one index contribute at
most $\sum_v\mu(v)^3$ to the covariance. Therefore
\[
 \operatorname{Var}(Z)
 =O\!\left(\frac{rQ_\mu}{t^2}+\frac{r^2}t\sum_v\mu(v)^3\right)
 =O\!\left(\frac{rQ_\mu}{t^2}+\frac{\sqrt r}tQ_\mu^{3/2}\right)
 =o(Q_\mu^2)
\]
uniformly, since $Q_\mu\ge1$. By Proposition~\ref{prob},
$\Prob(Z>3/2)=1-o(1)$ if $Q_\mu>2$, and
$\Prob(Z>3/2)=o(1)$ if $Q_\mu\le5/4$.

Sample $\lceil tr^{4\eta}\rceil$ fibers independently and uniformly
from the $M$ fibers. For each cell $C$, distinct $l,l'\in\LL$ and $a\in K$, retain the samples
from $\mathcal T(C,l,l')$. If at least $t$ are retained, apply
the preceding calculation to the values $L_{l'}(au)-B'_0$ of the
first $t$ retained samples. Conditional on which samples belong
to this set, these values are independent with distribution
$\mu_a$. Call the trial successful for $C,l,l',a$ if there
are at least $t$ retained samples and $Z>3/2$.

When $m_0\ge Mr^{-3\eta}$, the expected number retained is at least
$tr^\eta$, so fewer than $t$ are retained with probability
$o(1)$ by Proposition~\ref{prob}. When $m_0<Mr^{-5\eta}$,
at least $t$ are retained with probability $O(r^{-\eta})$
by Proposition~\ref{prob}. Perform $\lceil1000\log r\rceil$ independent
trials. By Proposition~\ref{hoeff} and a union bound over the
polynomially many choices of $C,l,l',a$, there is a choice of
samples for which a majority of trials succeed whenever
\eqref{eq:typeI-bad} holds, and a majority fail whenever
$m_0<Mr^{-5\eta}$ or $m_0>0$ and $\kappa(a)\le5/4$.

At row $(C,z)$ list all pairs $(u_*,l)\in(K\setminus R)\times\LL$
such that for $a=u_*+z$ and some $l'\in\LL\setminus\{l\}$ a
majority succeed.
At fixed $C,l,l'$, success of a majority requires
$m_0\ge Mr^{-5\eta}$ and $\kappa(a)>5/4$. By
\eqref{eq:typeI-mean} the proportion of such $a$ in $K$
is at most $4r^{1+5\eta}/M$. Taking the union over $l'$ gives
width at most
\[
             \frac{r}{r-1}\frac{4r^{1+6\eta}}M\le r^{-0.35},
\]
since $M\ge r^{1.379}/(10H_0)$.
The sampled tuples $(C',u,B'_0,l_{C'})$ determine these lists,
since they determine membership of each sample in every set
$\mathcal T(C,l,l')$.

\heading{Counting edges}
Suppose that the last system covers the rows of fewer than
$\sigma M$ fibers. Of the $\Lambda$ ordered pairs, discard those
incident to such fibers, at most $2\sigma M^2$. Also discard any
pair for which the corresponding set $\mathcal T$ in either
order has size less than $Mr^{-3\eta}$. For each first fiber
there are at most $|\LL|$ such sets, so at most
$2M^2|\LL|r^{-3\eta}=o(\sigma M^2)$ pairs are discarded this way.

For each remaining pair, $\kappa(a)\le2$ for the original set
$\mathcal T(C,l,l')$. The required parameter in the first fiber is
\[
                   X=\frac{L_{l'}(au)-B'_0-B_0}{l'-l}
\]
by \eqref{point}. Since $|B_P|\le r/50$, for fixed $P,l'$
the fraction of the original set $\mathcal T$ giving $X\in B_P$
is at most
\[
       \sqrt{(r/50)\sum_v\mu_a(v)^2}\le1/5
\]
by Cauchy--Schwarz. All of $\mathcal T$ was counted in $\Lambda$
for this $P$, so at most $\Lambda/5$ pairs fail at the first fiber.
The same bound holds at the second fiber. Since $\Lambda\ge100\sigma M^2$,
at least $\Lambda/2$ pairs have both parameters outside the respective
sets $B_P,B_{P'}$. Hence by \eqref{eq:pairweight}
\[
      \sum_{P,P'}p_{PP'}\ge\frac{\Lambda}{2(Dr)^2}
       =\Omega_{H_0}\!\left(\frac{n^2r^{-2-\rho}}{D^2}\right),
\]
contrary to the hypothesis since $D=r^{o(1)}$.

\heading{The number of systems}
Each application removes at least $\sigma n/(10H_0)$ fibers, so
there are $O_{H_0}(r^\rho)$ applications. The unions of the
successive lists have width at most
\[
 O_{H_0}\big(r^\rho(r^{-\eta}+r^{-6\rho}+r^{-0.35})\big)
                   \le r^{-\rho}.
\]
All the lists together are determined by the case used at each
application, the specified field elements, and at most
$r^{1/2+4\eta+\rho+o(1)}$ sample tuples. Each entry has polynomially
many possibilities. The number of resulting systems is thus at most
$\exp(r^{1/2+4\eta+\rho+o(1)})=\exp(o(s))$.
Take all such systems, omitting any of width greater than
$r^{-\rho}$. The family depends only on the fixed construction
and $s,f$, as required.
\end{proof}

\section{Lines of types II and III}\label{dense}

Fix a grid line of direction $i$ of type II or III and a color $j$.
Let $H$ be the graph on the cells of the line given by the arcs of
color $j$, ignoring orientations. Let $A=A_H$.
The two types use the same edge
rule. The set $\mathcal E$ of possible values of $e_C$ has size
$L=r^{1/4}$ in type II and $L=r^{32\eta}$ in type III.

In each cell $C$ identify the fiber at $(z,B_0)$ with the point
$P=\Phi_i(z,B_0)=X\theta+Y$ of $K$, so $X=z+m_i B_0$ and $Y=B_0$.
The cell is understood in this notation. For $v\in R$ put
$\pi_v(P)=Y-vX$.

Take a second fiber $P'=X'\theta+Y'$ in a different cell $C'$
and put $x=x_C$, $y=x_{C'}$. Let $t,w\in R$ be the parameters
in $P,P'$, respectively, and put $v=t-e_{C'}/x$ and
$w_0=w-e_C/y$. Comparing coefficients of $\theta$ and $1$ in
\eqref{eq:newmatch} gives
\begin{equation}\label{eq:proj}
 \pi_v(P)+\pi_v(P')+e_Ce_{C'}=xy(\delta-v^2),\qquad
 w_0=\frac{X+X'}{xy}-v,\qquad w=w_0+\frac{e_C}{y}.
\end{equation}
For fixed $P,P',t$ the first equation determines whether a solution
exists, and the other two give its unique second parameter. For fixed $P,P'$
there are at most two solutions $(t,w)$, since the first equation
is quadratic in $v$.

Let $f$ be a positive integer and let $\mathcal X\subseteq K$ have
$|\mathcal X|\le f$. For $v,b\in R$ put
$a_v(b)=|\{P\in \mathcal X:\pi_v(P)=b\}|$. Each pair of distinct points has
the same image under at most one of the maps $\pi_v$. Hence
\begin{equation}\label{eq:projenergy}
  \sum_{v,b\in R}a_v(b)^2
   \le r|\mathcal X|+|\mathcal X|(|\mathcal X|-1)\le rf+f^2 .
\end{equation}

For a positive integer $s$, select $f$ fibers in each of $s$
cells on the line and put $M=sf$.
Throughout this section assume
\begin{equation}\label{eq:range}
 f\le r^{1-5\eta},\qquad
 f\sqrt L\ge r^{1+11\eta},\qquad
 f\sqrt s\ge r^{1+7\eta}\sqrt L.
\end{equation}
We also require that in each cell at most $r/\sqrt L$ selected
fibers have any given first coordinate $X$.
The first and third inequalities in \eqref{eq:range} give
\[
                    s\ge Lr^{24\eta},\qquad M\ge Lr^{1+19\eta}.
\]
We first count solutions to \eqref{eq:proj} without the slope
restrictions. We then bound the number of solutions giving the same
slope and use this bound to count solutions with both slopes permitted.

\heading{Lists for the cell parameters}
For fixed $s,f$ we construct a family of $\exp(o(s))$ systems
of lists of width at most $r^{-\rho}$ for
$(x_C,e_C)\in R^\times\times\mathcal E$, independent of the random
choices. For any subset of the $s$ cells and $\omega\in R^\times$,
let $G_\omega$ be the matrix on this subset with entries
$\psi(\omega x_Cx_{C'})$ in row $C$ and column $C'$.
Write $\|\cdot\|$ for the Euclidean operator norm.
For some system in the family, after omitting all cells $C$ for
which $(x_C,e_C)$ is listed, the remaining cells satisfy
\begin{align}
 \big|\{C:e_C=E\}\big|&\le sr^\eta/L
                                  &&(E\in\mathcal E),\label{eq:balance}\\
 \|G_\omega\|^2&\le sr^{6\eta}
                                  &&(\omega\in R^\times).\label{eq:cellbound}
\end{align}
We retain the original values of $s,f,M$ in all estimates.

First list in every cell all pairs $(x,E)\in R^\times\times\mathcal E$
with $E$ violating \eqref{eq:balance}. There are at most $Lr^{-\eta}$ such values,
so the width is at most $r^{-\eta}$ and the number of choices is
at most $2^L=\exp(o(s))$. Omit these cells.

If \eqref{eq:cellbound} fails, choose a corresponding $\omega$.
Among nonempty sets of rows $I$ and columns $J$ of $G_\omega$
and complex numbers $a_C,b_{C'}$ of modulus one, maximize
\[
  \frac{1}{\sqrt{|I||J|}}
   \left|\sum_{C\in I,C'\in J}
                a_C b_{C'}\psi(\omega x_Cx_{C'})\right|.
\]
Fix a maximizing choice and put $n_1=|I|$, $n_2=|J|$.
By symmetry take $n_1\ge n_2$. Let $\kappa$ be the maximum
divided by $\sqrt{n_1n_2}$, so $0<\kappa\le1$.
We have
\begin{equation}\label{eq:large-average}
 \kappa^2 n_1n_2\ge \frac{\|G_\omega\|^2}{(1+\log r)^2}
      \ge s r^{6\eta-o(1)}.
\end{equation}
Indeed, let $u=(u_1,\ldots,u_n)$ be a unit vector with
$n\le s$ and $|u_1|\ge\cdots\ge|u_n|$. Then
\[
 \int_0^\infty\sqrt{|\{h:|u_h|\ge t\}|}\,dt
  =\sum_{h=1}^n |u_h|(\sqrt h-\sqrt{h-1})
  \le\sqrt{1+\log r}
\]
by Cauchy--Schwarz, since $n\le s\le r$. For both unit
vectors giving the norm, write each coordinate $u_h$ as a number
of modulus one times $\int_0^\infty\ind_{|u_h|\ge t}\,dt$.
Applying the maximum to the resulting row and column sets proves
\eqref{eq:large-average}.

For each $C\in I$ we have
\[
 \left|\frac1{n_2}\sum_{C'\in J}
                   b_{C'}\psi(\omega x_Cx_{C'})\right|\ge\kappa/2.
\]
Otherwise, when $n_1>1$, deleting that row increases the maximum,
since $1-\sqrt{1-1/n_1}\ge 1/(2n_1)$. The assertion is immediate
for $n_1=1$.

Choose $a=\min(n_2,\lceil n_1r^{-2\eta}\rceil)$ columns of $J$
uniformly without replacement. By \eqref{eq:large-average},
\[
                a\kappa^2\ge (s/n_1)r^{4\eta-o(1)} .
\]
Proposition~\ref{hoeff} and a union bound show that some
sample approximates the complex average above within $\kappa/8$
simultaneously for every possible $x_C\in R^\times$, even after
rounding the $b_{C'}$ to the nearest $r^{20}$-th roots of unity.
Indeed the rounding error is $O(r^{-20})=o(\kappa)$. Record the
sampled $x_{C'}$, rounded coefficients, $\omega$, and a multiple
of $r^{-20}$ in $[\kappa/4,3\kappa/8]$. At each cell the list consists of all
pairs whose first coordinate gives a sample average of modulus at
least this multiple. The list contains the data of all cells in $I$.
Since the sampled $x_{C'}$ are distinct, orthogonality bounds its
width by
\[
         O(1/(a\kappa^2))\le(n_1/s)r^{-4\eta+o(1)}.
\]

Omit all cells whose data have been listed and repeat until
\eqref{eq:cellbound} holds. The sum of the values of $n_1$ over
all stages is at most $s$. Moreover, $n_1\ge r^{6\eta-o(1)}$
by \eqref{eq:large-average}. Thus the total number of recorded
values, including the lengths of the samples, is
$O(sr^{-2\eta})$, each with $r^{O(1)}$ possible values. The unions
of the successive lists have width at most
$r^{-\eta}+r^{-4\eta+o(1)}\le r^{-\rho}$. Enumerating all such
records and retaining only unions of this width gives the asserted
family. Neither the cells omitted at each stage nor the selected
fibers are needed to form the lists from the records.

\heading{Counting without slope restrictions}
Consider any subset of the $s$ cells satisfying
\eqref{eq:balance} and \eqref{eq:cellbound}, and restrict all
cell indices to this subset. In each cell $C$ let $\mathcal P_C$ be its
set of $f$ selected fibers. Let $\mathcal Q_0$ be the set of ordered
quadruples $(P,t,P',w)$ with $P\in \mathcal P_C$, $P'\in \mathcal P_{C'}$,
$A_{CC'}=1$ and $t,w\in R$ satisfying \eqref{eq:proj}. We count
both orders regardless of the orientation of the arc.
In sums over quadruples, $C,C'$ are the cells of $P,P'$.

Group the second cells by $E=e_{C'}\in\mathcal E$, so that
$v=t-E/x_C$ in \eqref{eq:proj}. For each $C,C'$ and $E\in\mathcal E$
let $U_{C,E}:\mathcal P_C\times R\to[0,1]$ and $V_{C'}:\mathcal P_{C'}\times R\to[0,1]$
be arbitrary. Then
\begin{equation}\label{eq:unfiltered}
\begin{aligned}
 &\sum_{\mathcal Q_0} U_{C,e_{C'}}(P,v)V_{C'}(P',v)\\
 &\quad=\frac1r\sum_{E\in\mathcal E,\ v\in R}
  \sum_{\substack{C,C'\\ e_{C'}=E}} A_{CC'}
    \left(\sum_{P\in \mathcal P_C}U_{C,E}(P,v)\right)
    \left(\sum_{P'\in \mathcal P_{C'}}V_{C'}(P',v)\right)
    +O(r^{-3\eta}M^2).
\end{aligned}
\end{equation}
Indeed, expand the first equality of \eqref{eq:proj} in characters.
The zero frequency gives the main term. At frequency $\nu\in R^\times$,
the matrix on the cells for fixed $E,v$ has entries
\[
         A_{CC'}\psi(-\nu(\delta-v^2)x_Cx_{C'}+\nu e_C E)
                      \qquad(e_{C'}=E).
\]
Its norm is at most $\sqrt s\,r^{3\eta+o(1)}$.
To see this, note that $\delta-v^2\ne0$. The factor
$\psi(\nu e_C E)$ multiplies each row by a scalar of modulus one.
By Lemma~\ref{lem:arcs}, $A_{CC'}$ is a linear combination of
characters of the cell difference with sum of absolute coefficients
$r^{o(1)}$. Each character is a product of a factor on rows and a
factor on columns, both of modulus one. The bound now follows from
\eqref{eq:cellbound} and the triangle inequality.

For each fixed $C,E$, orthogonality and \eqref{eq:projenergy} give
\[
 \sum_{v,\nu}
 \left|\sum_{P\in \mathcal P_C}U_{C,E}(P,v)\psi(\nu\pi_v(P))\right|^2
 \le r(rf+f^2).
\]
The same estimate holds for $V_{C'}$. Summing over $E$, each
first cell occurs $L$ times and each second cell once. By
Cauchy--Schwarz over $E,v,\nu$, the total error is at most
\[
 \frac{\sqrt s\,r^{3\eta+o(1)}}{r}
    \sqrt{sLr(rf+f^2)}\sqrt{sr(rf+f^2)}
 \le M^2r^{3\eta+o(1)}\frac{2r\sqrt L}{\sqrt s\, f}.
\]
This is $O(r^{-3\eta}M^2)$ by \eqref{eq:range}, proving
\eqref{eq:unfiltered}.

\heading{Quadruples giving the same slope}
For $E\in\mathcal E$ and $P\in \mathcal P_C$ put $P_E=P+e_C E$ in
$K$. For $Z\in K$ let $b_E(Z)$ be the number of pairs $(C,P)$ with
$P\in \mathcal P_C$ and $P_E=Z$. We claim that
\begin{equation}\label{eq:translate}
     \frac1L\sum_{E\in\mathcal E}\sum_{Z\in K} b_E(Z)^2
                    =O\!\left(\frac{s^2 f\log r}{\sqrt L}\right).
\end{equation}
Pairs of cells with $e_C=e_{C'}$ contribute at most
$s^2 f r^\eta/L$ by \eqref{eq:balance}, and $r^\eta\le\sqrt L$.
For $e_C\ne e_{C'}$, fix $X$ and let $B,B'$ be the sets of second
coordinates of points in $\mathcal P_C,\mathcal P_{C'}$ with first coordinate $X$.
Writing $a=|B|,\ a'=|B'|$, we have
\[
 \frac1L\sum_{E\in\mathcal E}
   \big|(B+e_C E)\cap(B'+e_{C'} E)\big|
   \le \frac{aa'}r+\frac{\log r}{\sqrt L}\sqrt{aa'} .
\]
Indeed, expand the equality of the two translated coordinates in
characters. The zero frequency gives $aa'/r$. At nonzero frequencies
apply \eqref{eq:ebias} to the average over $E$, then Cauchy--Schwarz
and Parseval to the two character sums. Summing over $X$, the first
term contributes at most $f/\sqrt L$ since $a'\le r/\sqrt L$,
and the second at most $f(\log r)/\sqrt L$ by Cauchy--Schwarz.
This proves \eqref{eq:translate}.

Put $B_*=M r^{-1-7\eta}$. Omit from $\mathcal Q_0$ any
quadruple for which $b_E(P_E)>B_*$ with $E=e_{C'}$.
The number of pairs $(P,E)$ with this property, divided by $ML$,
is at most
\[
       \frac{\sum_{E,Z}b_E(Z)^2}{MLB_*}
       =O\!\left(\frac{r^{1+7\eta}\log r}{f\sqrt L}\right)
       =O\!\left(r^{-4\eta}\log r\right)
\]
by \eqref{eq:translate} and \eqref{eq:range}. By \eqref{eq:balance},
at most $Mr^\eta/L$ fibers belong to second cells with a given $E$.
Using \eqref{eq:unfiltered} with
$U_{C,E}=\ind_{b_E(P_E)>B_*}$ and $V_{C'}=1$, we omit at most
$O(r^{-2\eta}M^2)$ quadruples. Apply the same rule with the two
ends interchanged. Let $\mathcal Q$ be the remaining set. It is
invariant under reversal, and \eqref{eq:unfiltered} holds for
$\mathcal Q$ with error $O(r^{-2\eta}M^2)$.

For $(a,b)\ne(0,0)$ in $R^2$ write $[a:b]$ for its slope,
equal to $b/a$ if $a\ne0$ and $\infty$ otherwise.
For cells $C,C'$ and $t\in R$, put $v=t-e_{C'}/x_C$ and define
$g_{C'C}(t)$ to be the slope of $\Phi_i^{-1}(\theta+v)$. Thus
\[
                 g_{C'C}(t)=[1-m_i v:v].
\]
This is the slope required at $C'$. Similarly, for $w\in R$ put
$w_0=w-e_C/x_{C'}$. The slope required at $C$ is
$g_{CC'}(w)=[1-m_i w_0:w_0]$. Both maps are injective.
Let $U$ assign a value in $[0,1]$ to each pair $(P,t)$ with
$P\in \mathcal P_C$ and $t\in R$, and let $V_{C'}:R\cup\{\infty\}\to[0,1]$
be any function for each $C'$. By \eqref{eq:unfiltered},
\begin{equation}\label{gm:proj}
\begin{aligned}
 &\sum_{\mathcal Q} U(P,t)V_{C'}(g_{C'C}(t)) \\
 &\quad=\frac1r\sum_C\sum_{P\in \mathcal P_C}\sum_t U(P,t)
       \sum_{C'}A_{CC'}f V_{C'}(g_{C'C}(t))
       +O(r^{-2\eta}M^2).
\end{aligned}
\end{equation}
Indeed $U$ depends only on $C,P,E,v$, while the argument
of $V_{C'}$ is determined by $v$.

For $P\in \mathcal P_C$, $t\in R$ and a slope $u\in R\cup\{\infty\}$,
let $m(P,t,u)$ count the quadruples in $\mathcal Q$ with the
given $P,t$ and $g_{CC'}(w)=u$. We show that
\begin{equation}\label{gm:collision}
             \sum_{P,t,u}m(P,t,u)^2\le r^{-1-5\eta}M^3 .
\end{equation}
For $E\in\mathcal E$ let $m_E(P,t,u)$ count only those with $e_{C'}=E$, and put
$M_E=f|\{C':e_{C'}=E\}|$.
Two quadruples counted by the same $m_E(P,t,u)$ have the same
$v,w_0$. Put $Z=x_C(\theta+v)(\theta+w_0)$.
By \eqref{eq:newmatch}, $P'=x_{C'}Z-P_E$.
Thus if their second cells coincide so do the quadruples.
For distinct second cells $C',C''$ the two points $P',P''$
determine $Z,P_E$ uniquely since $x_{C'}\ne x_{C''}$.
There are at most $B_*$ choices for the first cell and point.
For each, $Z/x_C$ determines the sum and product of $v,w_0$,
giving at most two ordered choices. Since
$|\mathcal Q|\le2M^2$ and $M_E\le Mr^\eta/L$, we obtain
\begin{align*}
 \sum_{P,t,u}m(P,t,u)^2
 &\le L\sum_{E,P,t,u}m_E(P,t,u)^2\\
 &\le L\left(2M^2+2B_*\sum_E M_E^2\right)
 \le 2LM^2+2r^\eta B_* M^2\le r^{-1-5\eta}M^3,
\end{align*}
since $M\ge Lr^{1+19\eta}$ and $B_*=Mr^{-1-7\eta}$.

\heading{The random choice of slopes}
For each cell $C$ and slope $u$ put $Z_C(u)=\ind_{\{I_C(u)=i\}}$,
using the assignments in Section~\ref{parameters} even for reserved slopes.
For fixed $i$ these are independent Bernoulli variables of mean $p_0$.
Thus $u$ is permitted in $C$ precisely when $Z_C(u)=1$ and $u\notin\mathcal R$.
Put $\Lambda=\sum_{C,C'}A_{CC'}f^2$.

\begin{lemma}\label{lem:slopes}
With probability tending to one over the slope assignments, the
following holds simultaneously for all lines of types II and III, graphs of arcs
$H$, and sets of cells and fibers satisfying the preceding hypotheses.
At least
\[
                 (3/5)p_0^2 \Lambda-O(r^{-2\eta}M^2)
\]
quadruples in $\mathcal Q$ have both slopes permitted. For any
$0\le\epsilon\le1$ and sets $T_P\subseteq R$ indexed by the
fibers $P\in \mathcal P_C$, each of size at most
$\epsilon r$, at most
\[
                 \epsilon p_0^2 \Lambda+O(r^{-2\eta}M^2)
\]
of these quadruples satisfy $t\in T_P$. The same bound holds for
$w\in T_{P'}$.
\end{lemma}

\begin{proof}
First restrict $C,C'$ to disjoint sets of cells $I,J$,
respectively. Condition on all assignments in $J$. For the function
$V_{C'}(u)$ in \eqref{gm:proj} take either $Z_{C'}(u)$ or
$Z_{C'}(u)\ind_{u\in\mathcal R}$. Let $n(P,t,u)$ count those
quadruples counted by $m(P,t,u)$ with $C\in I,\ C'\in J$
and $V_{C'}(g_{C'C}(t))=1$. We claim that, simultaneously for
all these choices,
\begin{equation}\label{gm:l1}
    \sum_{C\in I}\sum_{P\in \mathcal P_C}\sum_t
    \left|\sum_u (Z_C(u)-p_0)n(P,t,u)\right|
                  = O(r^{-2\eta}M^2)
\end{equation}
with probability tending to one.

For each cell $C$ and slope $u$ put
$D_{C,u}=\sum_{P\in \mathcal P_C}\sum_{t\in R}m(P,t,u)$.
For pairs $(C,u)$ with $D_{C,u}>2fM/r$, the sum of $D_{C,u}$
is $O(r^{-2\eta}M^2)$. Indeed, apply \eqref{gm:proj} in reverse
order with first function one and second function the indicator of
these pairs. The left side is their sum of $D_{C,u}$, while the
main term is at most $fM/r$ per pair, by injectivity of
$g_{CC'}$. Thus the main term is at most half the left side.

Omit these pairs from the sum in \eqref{gm:l1}, changing it by at
most $O(r^{-2\eta}M^2)$. By independence of the remaining variables
and Cauchy--Schwarz, the conditional expectation of the new sum is at most
\[
    \left(Mr\sum_{P,t,u}m(P,t,u)^2\right)^{1/2}
           \le r^{-5\eta/2}M^2
\]
by \eqref{gm:collision}. Changing one assignment alters the sum by at
most $D_{C,u}$, and the sum of squares of these bounds is at most
\[
       (2fM/r)\sum_{C,u}D_{C,u}\le 4M^4/(sr).
\]
Proposition~\ref{mcdiarmid} gives probability at
most $\exp(-\Omega(sr^{1-4\eta}))$ of an upward deviation of
$r^{-2\eta}M^2$, uniformly in the conditioning.

For fixed $s,f$ there are $\exp(O(sf\log r))$ choices of cells,
their field elements, the sets $\mathcal P_C$, the restrictions $I,J$,
the two choices of the functions $V_{C'}$, the line and the color.
The arcs are fixed, so the line and color determine $H$.
Each cell and fiber has polynomially many possible coordinates,
and all these choices determine $\mathcal Q$ before the slopes are assigned. Since $f\le r^{1-5\eta}$, we may sum the probabilities
over these choices and over $s,f$. This proves \eqref{gm:l1}.

Consequently, for any $U$ as in \eqref{gm:proj}, in the sum
\[
      \sum_{\mathcal Q} U(P,t)Z_C(g_{CC'}(w))V_{C'}(g_{C'C}(t))
\]
we may replace $Z_C(g_{CC'}(w))$ by $p_0$ with error
$O(r^{-2\eta}M^2)$, simultaneously for all such $U$
and either choice of the functions $V_{C'}$. For the restriction $C\in I,C'\in J$
this follows from \eqref{gm:l1}. For the full sum, assign each
cell independently to $I$ or $J$ with equal probabilities and
average the restricted sums. Each ordered pair of distinct cells
occurs with probability $1/4$.

For each $C$ and distinct second cells $C',C''$ we also have,
simultaneously with probability tending to one,
\begin{align*}
 \sum_t Z_{C'}(g_{C'C}(t))&=p_0r+O(r^{2/3}),\\
 \sum_t Z_{C'}(g_{C'C}(t))Z_{C''}(g_{C''C}(t))
      &=p_0^2r+O(r^{2/3}).
\end{align*}
On restricting the first sum to $g_{C'C}(t)\in\mathcal R$,
its main term becomes $p_0|\mathcal R\cap g_{C'C}(R)|$.
These estimates follow from Proposition~\ref{hoeff}, since each
map is injective, the two cells in the second sum are distinct,
and only polynomially many choices of the maps occur.

Taking $U=1$, replacing the first indicator by $p_0$ and
applying \eqref{gm:proj} and the first estimate above shows that
$p_0^2 \Lambda+O(r^{-2\eta}M^2)$ quadruples satisfy
\[
           I_C(g_{CC'}(w))=I_{C'}(g_{C'C}(t))=i
\]
before excluding reserved slopes. Of these at most $p_0^2 \Lambda/5+O(r^{-2\eta}M^2)$ have the
second slope reserved, since $|\mathcal R|\le r/5$.
The same estimate holds for the first slope by reversal. This proves
the lower bound.

For the upper bound we may ignore the reserved slopes. Take
$U(P,t)=\ind_{t\in T_P}$, replace the first indicator by $p_0$,
and apply \eqref{gm:proj}. For each $C$, the preceding estimates
give
\[
 \frac1r\sum_t
 \left|\sum_{C'} A_{CC'} f
             (Z_{C'}(g_{C'C}(t))-p_0)\right|^2
   \le fM+O(r^{-1/3}M^2),
\]
where the diagonal terms contribute at most $sf^2=fM$.
Thus replacing the second indicator by $p_0$ in the main term
of \eqref{gm:proj} gives an additional error of at most
$O(M^2(s^{-1/2}+r^{-1/6}))$ by Cauchy--Schwarz.
This is $o(r^{-2\eta}M^2)$ by \eqref{eq:range}. The resulting
main term is at most $\epsilon p_0^2 \Lambda$ since $|T_P|\le\epsilon r$.
The other upper bound follows by reversal.
\end{proof}

\begin{lemma}\label{lem:medium}
With probability tending to one over the slope assignments, the
following holds on every line of type II or III and for every
color $j$. Select $f$ fibers in each of $s$ cells, with at most
$r/\sqrt L$ selected fibers at each first coordinate $X$ in
each cell. Put $M=sf$ and assume \eqref{eq:range}. If
\[
  |C_P|\ge(1-\epsilon_0)Dr\quad\text{for every selected fiber},
  \qquad \sum_{P,P'}p_{PP'}\le M^2 r^{-2-3\rho},
\]
then one of the $\exp(o(s))$ systems of lists constructed in this
section, of width at most $r^{-\rho}$ for $(x_C,e_C)$,
covers at least $s/2$ of the cells.
\end{lemma}

\begin{proof}
Use the system of lists giving \eqref{eq:balance} and
\eqref{eq:cellbound}. Suppose fewer than $s/2$ cells are covered.
In each remaining cell $C$ take all $f$ selected fibers for $\mathcal P_C$.
By \eqref{eq:arcweight}, summing over the remaining cells gives
\[
 \Lambda=f^2\sum_{C,C'}A_{CC'}\ge
 \frac{M^2}{4\alpha(H)}-sf^2\ge M^2r^{-o(1)},
\]
since $\alpha(H)=r^{o(1)}$ and $s\ge Lr^{24\eta}$.
For each selected $P$, the set $B_P$ of Section~\ref{sec:typeI}
has size at most $r/50$.
By Lemma~\ref{lem:slopes} with $T_P=B_P$, at least
\[
      (3/5-2/50)p_0^2 \Lambda-O(r^{-2\eta}M^2)\ge p_0^2 \Lambda/2
\]
quadruples have both slopes permitted and
$t\notin B_P$, $w\notin B_{P'}$, since $p_0=r^{-o(1)}$.
For each ordered pair of fibers these quadruples give distinct
ordered pairs of parameters. By \eqref{eq:pairweight},
\[
          \sum_{P,P'}p_{PP'}\ge \frac{p_0^2 \Lambda}{2(Dr)^2}
                        \ge M^2 r^{-2-o(1)},
\]
a contradiction.
\end{proof}

\section{Independent sets in the whole graph}\label{global}

Put
$T=\lceil Qr^{2+\xi+70\eta}\rceil$. We prove that, with
probability tending to one,
\[
                    \alpha(G_j)<T\qquad(1\le j\le k).
\]
The pairs assigned to the vertices of an independent set in $G_j$
on any one grid line form an independent set in the auxiliary graph
on that line. We use this fact to obtain sets $C_P$ to which
Lemmas~\ref{lem:typeI} and~\ref{lem:medium} apply.

\heading{Independent sets on one line}
Fix the slope assignments and, in each direction, the values of
$x_C,y_C,l_C,e_C$ used in that direction.
The parameter bijections and the vertex
labels remain random. We do not condition on the internal edges. Fix a
line, a color $j$, and $m_0>0$ fibers on the line. Consider the
auxiliary graph of Section~\ref{sec:typeI} on the union of their
sets $\Omega_P$. For every independent set $I$ of this graph
there is a set $B\subseteq I$ of size $O(r^{2+12\rho}\log r)$
determining sets $C_P\subseteq\Omega_P$ such that
\begin{equation}\label{rec}
        I\subseteq B\cup\bigcup_P C_P,\qquad
        \sum_{P,P'}p_{PP'}\le m_0^2 r^{-2-12\rho}.
\end{equation}

We modify the proof of Lemma~\ref{lem:selection}. Start with
$W_P=\Omega_P$ for each fiber $P$ and $B=\varnothing$.
For $v\in\bigcup_P W_P$ put
\[
        a(v)=\sum_{P:\, W_P\ne\varnothing}
                    \frac{|N(v)\cap W_P|}{|W_P|}.
\]
Stop if no vertex remains. Otherwise choose $v$ maximizing $a(v)$,
breaking ties by a fixed order. Stop if $a(v)<m_0r^{-2-12\rho}$.
Otherwise remove $v$. If $v\in I$, add it to $B$ and remove
all its neighbors as well. Repeat, taking $C_P=W_P$ upon termination.
Each addition to $B$ decreases $\sum_P\log(1+|W_P|)$ by at least
$a(v)/2$, since removing $b$ of $a>0$ elements decreases
$\log(1+a)$ by at least $b/(1+a)$. The initial sum is
$m_0\log(1+Dr)$, proving the bound on $|B|$.
The set $B$ determines all $C_P$, since a chosen vertex at
any deletion step lies in $I$ if and only if it lies in $B$.
No neighbor removed at such a step belongs to $I$. Finally, the
mean of $a(v)$ on each nonempty final $C_P$ equals
$\sum_{P'}p_{PP'}$. This proves \eqref{rec}.

\heading{Sizes of the sets of pairs}
Let $T_1$ be an integer with $T/(\log r)^4\le T_1\le T$.
Specify at most $T_1$ fibers in the grid and a color $j$.
On every line in each of the $d$ directions take one possible
$B$ in \eqref{rec} for the specified fibers there, using the empty
set if there are none. Write $C_{P,i}$ for the resulting set in
fiber $P$ and direction $i$. The number of choices of fibers,
color and sets $B$ is at most $r^{O(T_1)}$. Indeed, the grid
has polynomially many fibers and pairs, and the sum of the sizes
of all the sets $B$ is bounded by
\[
             O(dQr^{2+12\rho}\log r)=o(T_1).
\]

For a specified fiber $P$ call direction $i$ \emph{admissible} at $P$
if $|C_{P,i}|\ge(1-\epsilon_0)Dr$.
Call $P$ \emph{exceptional} if some type has fewer than $d_0/2$ admissible
directions at $P$. Fix $v$ distinct vertices in exceptional fibers.
The probability that each of the $v$ vertices, in its own fiber
$P$, receives a pair in $C_{P,i}$ in every direction $i$ is at most
\[
                       (1-\epsilon_0)^{v d_0/2}.
\]
To see this, fix a fiber $P$ and a direction $i$. For $h\in R$,
let $p_h$ be the fraction of labels $e\in[D]$ for which
$(h,e)_P\in C_{P,i}$. For $1\le a\le r$ the probability
that $a$ fixed vertices in this fiber are all
assigned pairs in $C_{P,i}$ equals
\[
    \binom ra^{-1}\sum_{\substack{U\subseteq R\\|U|=a}}
                   \prod_{h\in U}p_h
       \le \left(\frac{1}{r}\sum_{h\in R}p_h\right)^a .
\]
Indeed the parameters are sampled without replacement and the
labels independently. To prove the inequality, maximize the left
side for fixed sum, choosing among maximizers one with least sum of
squares. Replacing any two unequal entries by their average does not
decrease the left side and decreases the sum of squares, so all
entries are equal. In each inadmissible direction the mean of
the $p_h$ is less than $1-\epsilon_0$. Each exceptional fiber has
at least $d_0/2$ such directions. Independence over fibers and
directions gives the desired bound.

Taking $v=\lceil T_1/2\rceil$ and summing over all the choices,
including the $v$ vertices and $T_1$, gives probability $o(1)$
since $d_0/(\log r)^2\to\infty$. This holds uniformly in the choices
at the cells and the slope assignments. Thus with probability
$1-o(1)$ fewer than $\lceil T_1/2\rceil$ vertices in exceptional
fibers have their pairs in all the corresponding $C_{P,i}$,
simultaneously for every choice above. This assertion does not
involve the internal edges.

\heading{Choosing fibers and directions}
Suppose that for some $j\in[k]$, $G_j$ has an independent set of
size $T$. Assume the uniform
conclusion above and the internal independence bounds of
Section~\ref{sec:cellcycles}. Group the fibers meeting the set
according to the number of vertices of the set they contain, using
intervals $[w,2w)$ with $w$ a power of two. Retain a group with
the most vertices. Group the cells by the number of retained fibers
in them, using intervals $[f_0,2f_0)$ with $f_0$ a power of two.
Again retain a group with the most vertices. Since there were
$O(\log r)$ groups in each partition, the number $T_1$ of remaining
vertices and the number $J_0$ of remaining cells satisfy
\[
 T_1\ge T/(\log r)^4,\qquad
 J_0f_0w\le T_1\le4J_0f_0w,\qquad
 w\le r^{0.615+\xi},\qquad f_0w\le r^{2+\eta/2}.
\]
Since $2+\xi-(0.615+\xi)=1.385$, for large $r$ we obtain
\begin{equation}\label{eq:globallower}
               J_0\ge Qr^{60\eta},\qquad
               J_0 f_0\ge Qr^{1.383}.
\end{equation}

Specify precisely these remaining fibers. On each line the
pairs of the remaining vertices are distinct and form an
independent set in its auxiliary graph. Apply \eqref{rec} on
each line. At most $o(T_1)$ vertices have a pair in some $B$.
All others have their pairs in the corresponding $C_{P,i}$
in every direction. Thus at least $T_1/3$ vertices are in fibers
with at least $d_0/2$ admissible directions of each type.
There are at least $J_0 f_0/6$ such fibers since each has at most
$2w$ vertices of the set.

Choose the type of direction according to the number of fibers per
cell. The table gives the value of $L$ when it is used.
\[
\begin{array}{cclc}
\toprule
 \text{Type} & \text{Range of } f_0 & L & \text{Lemma}\\
\midrule
 \mathrm{I} & f_0<r^{0.88} & \text{---} & \ref{lem:typeI}\\
 \mathrm{II} & r^{0.88}\le f_0<r^{1+32\eta} & r^{1/4} & \ref{lem:medium}\\
 \mathrm{III} & f_0\ge r^{1+32\eta} & r^{32\eta} & \ref{lem:medium}\\
\bottomrule
\end{array}
\]
Only in type II do we impose an additional restriction at this stage.
For direction $i$ to be admissible at the fiber at $(z,B_0)$, we require
that $X=z+m_iB_0$ occur at most $r^{0.875}$ times among the
specified fibers in its cell. For each $i$ at most $2f_0/r^{0.875}$
lines $z+m_iB_0=X$ in the cell violate this restriction.
Since the $m_i$ are distinct, lines for different directions meet
in at most one point. Thus the number of fibers in a cell that
violate the restriction in two or more directions is at most
\[
             d_0^2(2f_0/r^{0.875})^2=o(f_0),
\]
since $f_0<r^{1+32\eta}$ in type II.
Omit these fibers. At every other fiber at most one direction
becomes inadmissible.

At least $J_0 f_0/7$ fibers now have $d_0/3$ or more admissible
directions of the chosen type. A uniformly chosen set of $H_0$
directions of this type consists entirely of admissible directions
at any one such fiber with probability at least $4^{-H_0}$ for
large $r$. Put $c=4^{-H_0}/7$. By averaging there is a set of
$H_0$ directions admissible at the same $c J_0 f_0$ or more fibers.
Retain the cells having at least $c f_0/2$ such fibers and in each
keep exactly $F_1=\lceil cf_0/2\rceil$ of them. Since no cell had
more than $2f_0$ specified fibers, the number $J_1$ of retained
cells is at least $cJ_0/4$.

\heading{Applying the estimates on lines}
In each chosen direction $i$, let $s$ be the number of retained cells
on a line and $m_0$ its original number of specified fibers.
Omit the line from consideration if
\[
        s<r^{56\eta},\qquad sF_1<r^{1.382},\qquad
        \text{or}\qquad m_0>r^\rho sF_1 .
\]
The number of retained cells on lines omitted for either of the
first two reasons is at most
$Q(r^{56\eta}+r^{1.382}/F_1)=o(J_1)$ by \eqref{eq:globallower}.
For the last reason the number is at most
$2J_0 f_0/(r^\rho F_1)=o(J_1)$, since
$\sum m_0\le 2J_0 f_0$ in each direction.

On each remaining line all retained fibers satisfy
$|C_{P,i}|\ge(1-\epsilon_0)Dr$. Using $C_P=C_{P,i}$ in the
definition of $p_{PP'}$, we obtain from \eqref{rec}
\[
                    \sum_{P,P'}p_{PP'}
                   \le m_0^2r^{-2-12\rho}
                   \le(sF_1)^2 r^{-2-10\rho}.
\]
For type I we have $F_1\le2r^{0.88}$, so $s\ge r^{0.501}$
for large $r$. Lemma~\ref{lem:typeI} applies with $f=F_1$.

For types II and III we use Section~\ref{dense}. Take $f=\min\{F_1,r^{1-5\eta}\}$. We check
the three inequalities in \eqref{eq:range}. The first follows from
the choice of $f$.

\emph{Type II.} We have $L=r^{1/4}$ and
$cf_0/2\le F_1\le f_0<r^{1+32\eta}$. Thus $f\ge r^{0.879}$ and
$f/F_1\ge r^{-37\eta}$ for large $r$. Since $sF_1\ge r^{1.382}$,
we have $sf\ge r^{1.38}$ and hence
\[
       f\sqrt L\ge r^{1.004},\qquad
       f\sqrt s=\sqrt{f(sf)}\ge r^{1.129}.
\]
These imply the last two inequalities in \eqref{eq:range}.
By the choice of the directions no first coordinate occurs more
than $r/\sqrt L=r^{0.875}$ times in a retained cell.

\emph{Type III.} Here $L=r^{32\eta}$. For large $r$ we have
$F_1\ge cf_0/2\ge r^{1+16\eta}=r\sqrt L$, so $f=r^{1-5\eta}$. Since $s\ge r^{56\eta}$,
\[
       f\sqrt L=r^{1+11\eta},\qquad
       f\sqrt s\ge r^{1+23\eta}=r^{1+7\eta}\sqrt L.
\]

In both cases choose a uniform $f$-subset of the $F_1$ fibers in
each retained cell, independently across cells. In type III at most
$r$ fibers in a cell have any given first coordinate. Put
$h=\lceil r/\sqrt L\rceil$. The probability of choosing at least $h$
fibers with this coordinate is at most
\[
    \binom rh(f/F_1)^h\le
       \left(\frac{\mathrm e rf}{hF_1}\right)^h=o(r^{-3}),
\]
since $rf/(hF_1)\le f/r=r^{-5\eta}$. Thus with probability $1-o(1)$
the restriction on first coordinates holds in every cell on the line.

Since $p_{PP'}=0$ within a cell, the expected sum of $p_{PP'}$
over the chosen fibers is at most
$(sf)^2r^{-2-10\rho}$. By Proposition~\ref{prob} there is a choice
satisfying the restriction on first coordinates and having sum at
most $2(sf)^2r^{-2-10\rho}\le(sf)^2r^{-2-3\rho}$. We may therefore
apply Lemma~\ref{lem:medium}. We can make these choices separately
on each line since the conclusion concerns only the values of
$(x_C,e_C)$.

For types II and III the systems of lists cover at least
$J_1/2-o(J_1)$ cells per direction. Counting pairs of cells and
directions, at least $J_1/5$ cells are each covered in at least
$H_0/5$ directions. For type I at most
$J_1F_1/10+o(J_1F_1)$ pairs of a fiber and a chosen direction
have the row of the fiber uncovered, counting all fibers on
omitted lines. Therefore all but at most $J_1F_1/10+o(J_1F_1)$
fibers have their row covered in every chosen direction.
Since each cell contains $F_1$ retained fibers, at least $J_1/2$
cells have such a row.

\heading{Counting the possible systems of lists}
Fix $J_1,F_1,j$ and the $H_0$ directions. The number of choices of
the line sizes $s$, the omitted lines and the systems of lists
in one direction is at most
\[
                   (Q+2)^Q\exp(J_1)=\exp(J_1+o(J_1)).
\]
Indeed, each line is either omitted or assigned a size
$s\in\{0,\dots,Q\}$. For each line used there are at most
$\exp(o(s))$ systems by the corresponding lemma, and
$\sum s\le J_1$ over these lines. Also $Q\log Q=o(J_1)$ by
\eqref{eq:globallower}. We can choose the $J_1$ cells, the subset
of covered cells, their sets of covering directions and, in type I,
one row per covered cell in at most
\[
                 (2^{H_0+1}Q^2r)^{J_1}\le r^{5J_1}
\]
ways for large $r$. No further choice of fibers is needed to
test membership in these lists.

All these systems come from families fixed before the random
choices. Fix the cells and directions to be tested and, in
type I, one row in each such cell. Expose the pairs of field
elements tested for membership in the lists successively.
For each direction and line the values $x_C$ are sampled without
replacement from $R^\times$. At most $Q-1$ values are already
used. The other choices in each cell are independent. For type I
the map $(x_C,y_C)\mapsto x_C\theta+y_C$ is a bijection from
$R^\times\times R$ to $K\setminus R$. Thus for every type the
conditional probability that the next pair belongs to its list
is at most
\[
              \frac{r-1}{r-Q}\,r^{-\rho}\le2r^{-\rho}
\]
since $Q=r/5$. There are at least $H_0J_1/25$ required memberships.
Multiplying these conditional bounds and summing over the choices gives
\[
       r^{5J_1}\exp(H_0J_1+o(J_1))(2r^{-\rho})^{H_0J_1/25}
                    \le r^{-20J_1},
\]
since $H_0=\lceil1000/\rho\rceil$.
Summing over all sizes, colors and sets of directions gives $o(1)$.
Together with the bounds on the internal graphs, the uniform
estimate for the sets $C_{P,i}$ and the event in
Lemma~\ref{lem:medium}, this proves $\alpha(G_j)<T$ simultaneously
for all $j$ with probability tending to one.

\section{Proof of Theorem~\ref{main}}

\begin{proposition}\label{iteration}
Let $\xi\ge0$ be fixed. If $J$ is a quadrilateral-free graph on $[r]$
with $\alpha(J)\le r^{0.615+\xi}$, then with high probability
the construction gives a quadrilateral-free graph $G$ with
\[
 |V(G)|=r^5/25,\qquad \alpha(G)\le r^{3+\xi+70\eta+o(1)}.
\]
\end{proposition}

\begin{proof}
The estimates in Sections~\ref{sec:internal}--\ref{cycles}
and Section~\ref{global} hold simultaneously with high probability.
On this event
Lemma~\ref{outercycles} and the bound on $\alpha(G_j)$ give
\[
 \begin{aligned}
 |V(G)|&=Q^2r^3=r^5/25,\\
 \alpha(G)&=O\!\left(k(\log N)^{17}Qr^{2+\xi+70\eta}\right).
 \end{aligned}
\]
Since $Q=r/5$ and $k(\log N)^{17}=r^{o(1)}$, the result follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $0<\varepsilon<1$ and choose a rational number
$0<\eta<10^{-8}$ such that
\[
             (5/3-\varepsilon)(3+70\eta)<5 .
\]
For a sufficiently large integer $n$ take the least $m$ in
\eqref{orders} with $r^5/25\ge n$. Consecutive values of $r$ have
ratio $5^{4B_\eta}$, so $r=n^{1/5+o(1)}$.

Take $J=J_r$ from Lemma~\ref{initial}. For large $r$ we have
$\alpha(J)\le r^{0.675}$. Apply Proposition~\ref{iteration} with
$\xi=0.06$ and restrict the graph obtained to any $n$ vertices.
Since
\[
              \frac{3.06+70\eta}{5}<0.615,
\]
this gives, for every sufficiently large $n$, a quadrilateral-free graph
$J'_n$ on $n$ vertices with $\alpha(J'_n)\le n^{0.615}$.

Now take $J=J'_r$ and apply Proposition~\ref{iteration} with
$\xi=0$. Restricting again to $n$ vertices gives a quadrilateral-free
graph with independence number at most $n^{(3+70\eta)/5+o(1)}$.
For a positive integer $t$ take $n=\lceil t^{5/3-\varepsilon}\rceil$.
By the choice of $\eta$, the independence number is less than $t$
for all sufficiently large $t$. Consequently
$r(C_4,K_t)>n\ge t^{5/3-\varepsilon}$. This also proves the result
for $\varepsilon\ge1$.
\end{proof}

\section{AI Declaration}

The proof was produced by ChatGPT 6.3 Astra after extensive human collaboration. The authors have partially re-written the output of Astra and are in the process of digesting the entire proof and producing a fully human exposition of the result.

\setlength{\parskip}{0pt}


\begin{thebibliography}{99}

\bibitem{AKS}
M.~Ajtai, J.~Koml\'os and E.~Szemer\'edi,
\href{https://doi.org/10.1016/0097-3165(80)90030-8}{A note on Ramsey numbers},
\emph{J. Combin. Theory Ser. A} \textbf{29} (1980), 354--360.

\bibitem{AS}
N.~Alon and J.~H. Spencer,
\emph{The Probabilistic Method}, 4th ed.,
Wiley, Hoboken, NJ, 2016.

\bibitem{BB}
K.~Balodis, S.~Ben-David, M.~G\"o\"os, S.~Jain and R.~Kothari,
\href{https://doi.org/10.1137/22M1480616}{Unambiguous DNFs and Alon--Saks--Seymour},
\emph{SIAM J. Comput.}, Special Section FOCS 2021 (2023),
FOCS21-157--FOCS21-173.

\bibitem{BK}
T.~Bohman and P.~Keevash,
\href{https://doi.org/10.1007/s00222-010-0247-x}{The early evolution of the $H$-free process},
\emph{Invent. Math.} \textbf{181} (2010), 291--336.

\bibitem{CJMPS}
M.~Campos, M.~Jenssen, M.~Michelen, F.~Pfender and J.~Sahasrabudhe,
\href{https://doi.org/10.1007/s00493-026-00226-x}{A polynomial improvement for the odd cycle--complete Ramsey numbers},
\emph{Combinatorica} \textbf{46} (2026), Paper No.~32.

\bibitem{CaroLi}
Y.~Caro, Y.~Li, C.~C. Rousseau and Y.~Zhang,
\href{https://doi.org/10.1016/S0012-365X(99)00399-4}{Asymptotic bounds for some bipartite graph: complete graph Ramsey numbers},
\emph{Discrete Math.} \textbf{220} (2000), 51--56.

\bibitem{CH}
T.-M.~Cheung, H.~Hatami, P.~Hatami and K.~Hosseini,
\href{https://doi.org/10.4230/LIPIcs.ICALP.2023.42}{Online learning and disambiguations of partial concept classes},
in \emph{50th International Colloquium on Automata, Languages, and Programming},
Leibniz Int. Proc. Inform. \textbf{261}, Schloss Dagstuhl, 2023, 42:1--42:13.

\bibitem{CMMV}
D.~Conlon, S.~Mattheus, D.~Mubayi and J.~Verstra\"ete,
\href{https://doi.org/10.1112/blms.13040}{Ramsey numbers and the Zarankiewicz problem},
\emph{Bull. Lond. Math. Soc.} \textbf{56} (2024), 2014--2023.

\bibitem{Er88}
P.~Erd\H{o}s,
\href{https://doi.org/10.1016/0012-365X(88)90196-3}{Problems and results in combinatorial analysis and graph theory},
\emph{Discrete Math.} \textbf{72} (1988), no.~1--3, 81--92.

\bibitem{EFRS}
P.~Erd\H{o}s, R.~J. Faudree, C.~C. Rousseau and R.~H. Schelp,
\href{https://doi.org/10.1002/jgt.3190020107}{On cycle--complete graph Ramsey numbers},
\emph{J. Graph Theory} \textbf{2} (1978), 53--64.

\bibitem{Hoeff}
W.~Hoeffding,
\href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables},
\emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), 13--30.

\bibitem{JLR}
S.~Janson, T.~\L uczak and A.~Ruci\'nski,
\emph{Random Graphs}, Wiley, New York, 2000.

\bibitem{Kim}
J.~H. Kim,
\href{https://doi.org/10.1002/rsa.3240070302}{The Ramsey number $R(3,t)$ has order of magnitude $t^2/\log t$},
\emph{Random Structures Algorithms} \textbf{7} (1995), 173--207.

\bibitem{LZ}
Y.~Li and W.~Zang,
\href{https://doi.org/10.1023/B:JOCO.0000017383.13275.17}{The independence number of graphs with a forbidden cycle and Ramsey numbers},
\emph{J. Comb. Optim.} \textbf{7} (2003), 353--359.

\bibitem{LN}
R.~Lidl and H.~Niederreiter,
\emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and
its Applications \textbf{20}, Cambridge University Press, Cambridge, 1997.

\bibitem{MMY}
J.~Ma, D.~Mubayi and F.~Yang,
\emph{Optimal Ramsey exponents for odd cycles versus cliques},
preprint, \href{https://hexagonmath.org/2612.05532v1}{Hexagon:2612.05532v1}, 2026.

\bibitem{McD}
C.~McDiarmid,
\href{https://doi.org/10.1017/CBO9781107359949.008}{On the method of bounded differences},
in \emph{Surveys in Combinatorics, 1989} (J.~Siemons, ed.),
London Math. Soc. Lecture Note Ser. \textbf{141},
Cambridge University Press, Cambridge, 1989, 148--188.

\bibitem{MV}
D.~Mubayi and J.~Verstra\"ete,
\href{https://doi.org/10.4171/JEMS/1359}{A note on pseudorandom Ramsey graphs},
\emph{J. Eur. Math. Soc.} \textbf{26} (2024), 153--161.

\bibitem{Qu}
B.~Quintero,
\emph{Counting independent sets in pseudorandom graphs and multicolour Ramsey numbers},
preprint, \href{https://hexagonmath.org/2612.05744v1}{Hexagon:2612.05744v1}, 2026.

\bibitem{Sp}
J.~Spencer,
\href{https://doi.org/10.1016/0012-365X(77)90044-9}{Asymptotic lower bounds for Ramsey functions},
\emph{Discrete Math.} \textbf{20} (1977), 69--76.

\bibitem{Su}
B.~Sudakov,
\href{https://doi.org/10.37236/1662}{A note on odd cycle--complete graph Ramsey numbers},
\emph{Electron. J. Combin.} \textbf{9} (2002), Note~1.

\bibitem{Tur}
P.~Tur\'an, Egy gr\'afelm\'eleti sz\'els\H{o}\'ert\'ekfeladatr\'ol,
\emph{Mat. Fiz. Lapok} \textbf{48} (1941), 436--452.

\end{thebibliography}
\end{document}